\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[hmargin=31mm,top=29mm,bottom=30mm]{geometry}
\usepackage{lmodern}
\usepackage{amssymb,booktabs,flafter}
\usepackage{xcolor}
\definecolor{sea}{HTML}{006B70}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\CP}{\mathbb{CP}}
\newcommand{\HP}{\mathbb{HP}}
\newcommand{\so}{\mathfrak{so}}

\newcommand{\spalg}{\mathfrak{sp}}

\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\scal}{\operatorname{scal}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\grad}{\operatorname{grad}}
\newcommand{\Vol}{\operatorname{Vol}}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks
\hypersetup{
  pdftitle={The second-best Einstein metric in dimensions seven through eleven},
  pdfauthor={Liangqi Duan and Renwen Tian}
}

\title[The second-best Einstein metric in dimensions 7--11]{The second-best Einstein metric in\\ dimensions seven through eleven}
\author{Liangqi Duan}
\address[Liangqi Duan]{School of Mathematical Sciences, Beijing Normal University, Beijing 100875, China}
\email{202311999051@mail.bnu.edu.cn}
\author{Renwen Tian}
\address[Renwen Tian]{School of Mathematical Sciences, Beijing Normal University, Beijing 100875, China}
\email{renwen.tian@mail.bnu.edu.cn}
\date{January 2, 2027}
\subjclass[2020]{Primary 53C25, 53C24; Secondary 53C21, 53C35}
\keywords{Einstein manifold, Weyl curvature operator, pinching, rigidity, second-best Einstein metric, sum of squares, DDVV inequality}
\numberwithin{equation}{section}

\begin{document}

\begin{abstract}
Consider closed connected Einstein manifolds $(M^d,g)$ with $\Ric=\lambda g$, $\lambda>0$, and nonconstant sectional curvature. The second-best Einstein metric conjecture of B\"ohm and Wilking states that for every $d\ge7$ the Hilbert--Schmidt ratio $\max_M\|W\|/\lambda$ is minimized, uniquely on universal covers, by the balanced Einstein product of round spheres $S^{\lfloor d/2\rfloor}\times S^{\lceil d/2\rceil}$. For $d\ge12$ the conjecture was recently proved by means of sharp cubic estimates for the Weyl curvature operator and Ricci flow invariant curvature cones. Both methods fail below dimension twelve, because the zero-extended Weyl operator of $\CP^2$ violates the cubic bound.

We prove the conjecture in the five remaining dimensions $7\le d\le 11$. The second Bianchi identity and an integration by parts express the integral of Poljsak's semisymmetry defect $S=\sum_a\|\rho(RE_a)W\|^2$ in terms of $\nabla W$. Together with the Simons identity, this replaces the false cubic bound by a mixed inequality $\alpha K+H\ge0$ of degree six, with $\alpha>3d$. We prove this inequality over $\Q$ in every dimension $7\le d\le 11$. The certificates are sums of squared Casimir words, obtained by a self-contained Lie--Racah construction and taken modulo explicit alternating determinants. Cartan's classification then excludes all other compact locally symmetric candidates.

The same inequality, combined with signed weighted Simons identities and spherical Sobolev interpolation, gives sharp weighted fifth-moment and volume-normalized $L^8$ pinching for $7\le d\le 11$. In dimension $11$ we also obtain sharp critical $L^{11/2}$ pinching and its conformal Yamabe--Weyl form; here a rank-one resolvent estimate is coupled to Ge's real skew-symmetric DDVV inequality. In each fixed dimension the balanced threshold is isolated from above, without any noncollapsing assumption. Finally, we prove that $1280$ Lie--Casimir moments of bounded length span the degree-six $O(d)$-invariants for every $d\ge5$, except at $d=8$, where they span the $46$-dimensional subspace fixed by triality. By contrast, norm-power multipliers $N^s$ cannot produce sharp sum-of-squares bounds in odd dimensions $d\ge 12+4s$.
\end{abstract}
\maketitle

\section{Introduction}

Let $(M^d,g)$ be a closed connected Einstein manifold with $\Ric=\lambda g$, $\lambda>0$, and $d\ge4$. Up to scaling, the round sphere $S^d$ and its quotients are characterized among such manifolds by the vanishing of the Weyl curvature operator $W$. Positive Einstein metrics are nevertheless plentiful, even on spheres. Jensen \cite{jensen73} found homogeneous squashed metrics on $S^{4m+3}$ ($m\ge1$), and Bourguignon and Karcher \cite{bk78} found a $\operatorname{Spin}(9)$-invariant one on $S^{15}$; by Ziller's classification \cite{ziller82}, this completes the list of homogeneous Einstein metrics on spheres. B\"ohm \cite{boehm98} constructed infinitely many pairwise non-isometric inhomogeneous Einstein metrics on each of $S^5,\dots,S^9$, and Boyer, Galicki and Koll\'ar \cite{bgk05} found large families of Sasakian--Einstein metrics on odd-dimensional and exotic spheres. We ask how close a non-round positive Einstein metric can come to constant curvature, and which geometry attains the optimal threshold.

At a point $x\in M$ the curvature operator $R_x$ on $\Lambda^2 T_x M$ has the orthogonal decomposition
\[
 R_x = \frac{\lambda}{d-1}I + W_x,
\]
where $I$ is the identity on $\Lambda^2 T_x M$. We endow $\Sym^2(\Lambda^2 T_x M)$ with the Hilbert--Schmidt inner product $\ip{A}{B}=\tr_{\Lambda^2}(A^T B)$. The angle between $R_x$ and the ray of constant positive curvature is then given by
\[
 \tan\angle(R_x,I)=\sqrt{\frac{2(d-1)}{d}}\,\frac{\|W_x\|}{\lambda}.
\]
Following B\"ohm and Wilking \cite{oberwolfach07,bw08} and Poljsak \cite{poljsak23}, we call a non-round closed positive Einstein $d$-manifold a \emph{second-best Einstein metric} if it minimizes $\max_M\|W\|/\lambda$ or, equivalently, $\max_M\angle(R_x,I)$. Both quantities are unchanged under scaling and under Riemannian coverings. The minimizers should therefore be classified on the level of universal covers and up to homothety.

If the universal cover is reducible, a direct computation (Proposition~\ref{prop:reducible}) shows that up to scaling the unique minimizer of $\max_M\|W\|/\lambda$ is the \emph{balanced Einstein product of round spheres}
\[
 S^p\times S^q,\qquad p=\lfloor d/2\rfloor,\quad q=\lceil d/2\rceil,
\]
where both factors have the same Einstein constant $\lambda$. Let $\theta_d=\lambda/\|W\|$ on this product. Then
\begin{equation}\label{eq:theta-def}
 \theta_d^2 = \frac{2(d-1)(p-1)(q-1)}{pq(d-2)}.
\end{equation}
Comparing \eqref{eq:theta-def} with complex projective space shows why the picture changes in dimension seven. By Bourguignon and Karcher \cite{bk78}, $\CP^r$ ($d=2r$) satisfies $\cos^2\angle(\CP^r,I)=(r+1)/(2(2r-1))$, whereas $\cos^2\angle(S^r\times S^r,I)=(r-1)/(2r-1)$. Thus in dimension $4$ the space $\CP^2$ is strictly closer to the round ray than $S^2\times S^2$ (cf.~\cite{yang00} for pinching of Einstein four-manifolds). In dimension $6$ both $\CP^3$ and $S^3\times S^3$ have $\cos^2\angle=2/5$, although their curvature operators have different ranks, namely $9$ and $6$. From dimension $7$ on, the angle of $S^p\times S^q$ is strictly smaller than that of every other compact symmetric space. Wilking conjectured that for every $d\ge7$ the balanced product $S^p\times S^q$ uniquely attains the infimum of $\max_M\|W\|/\lambda$ on universal covers among all non-round closed positive Einstein $d$-manifolds. The conjecture grew out of the B\"ohm--Wilking program \cite{oberwolfach07} and is recorded by Poljsak in \cite[Conjecture~B]{poljsak23}.

The B\"ohm--Wilking program, announced at Oberwolfach in 2007 \cite{oberwolfach07}, ties this question to a family of Ricci flow invariant curvature cones $\Omega(a)$. The family interpolates between the cone $\scal\ge d L_d\|W\|$ ($L_d^2=2(d-1)(d-2)/d^2$), which does not involve the trace-free Ricci tensor, and the positive constant-curvature ray. It refines Huisken's pinching condition \cite{huisken85} (see also \cite{bw08,knopf09}). Invariance near the round ray was established by Beitz \cite{beitz18}, and Xu \cite{xu25} proved it quantitatively for $a\in[d/4-1/d,d/4]$ in dimensions $d\ge11$. In dimensions $d\ge12$, cone invariance and Einstein rigidity both reduce to a pointwise algebraic bound for Hamilton's Weyl cubic form $\Phi(W)=\ip{W^2+W^\#}{W}$ \cite{hamilton86}. Indeed, by the integrated Simons equation $\frac12\int_M\|\nabla W\|^2=\int_M(\Phi(W)-\lambda\|W\|^2)$ (cf.~\cite{tran17}), a universal estimate $|\Phi(W)|\le\theta_d\|W\|^3$ gives $\max_M\|W\|/\lambda\ge1/\theta_d$ on every non-round such manifold. J\"ager \cite{jaeger16} proved the cubic bound for diagonal Weyl operators in even dimensions $d\ge16$. Poljsak \cite[Conjecture~A]{poljsak23} formulated the bound $\Phi(W)\le\theta_d\|W\|^3$ for unit critical points of $\Phi$ in $d\ge12$, and in $8\le d\le 11$ outside the $SO(d)$-orbit of the zero-extended Weyl operator of $\CP^2$.

The regime $d\ge12$ has now been settled completely. Ludewig \cite{ludewig26} proved the sharp even-dimensional bound $\Phi(W)\le L_d\|W\|^3$ by $O(d)$-equivariant sums of squares, and deduced the classification of even-dimensional Einstein metrics and shrinking solitons for $d\ge12$. He also observed that unmultiplied sums of squares of degree six cannot improve past $L_d^2$ in odd dimensions. Xu \cite{xu26} proved the sharp cubic estimate $|\Phi(W)|\le\theta_d\|W\|^3$, with a complete characterization of equality, for all $d\ge12$, even and odd. This yields the invariance of the B\"ohm--Wilking cones, as well as pointwise and critical $L^{d/2}$ rigidity of the second-best Einstein metric, in all dimensions $d\ge12$.

Neither argument of the $d\ge12$ theory survives below dimension twelve, and the reason is one explicit Weyl operator. Let $U_0$ be the unit Weyl curvature operator of $\CP^2$, extended by zero to $\R^d$. It is a critical point of $\Phi$ on the unit sphere with $\Phi(U_0)=\sqrt{3/2}$. On the other hand, $\theta_d$ is strictly increasing in $d$ and crosses $\sqrt{3/2}$ between dimensions $11$ and $12$:
\[
 \theta_{11}^2 = \frac{40}{27} < \frac32 < \frac{55}{36} = \theta_{12}^2.
\]
Hence no pure Weyl cubic inequality $|\Phi(W)|\le\theta_d\|W\|^3$ holds on the space $W_d$ of algebraic Weyl operators when $7\le d\le 11$. Moreover, Xu \cite[Theorem~2]{xu26} showed that in these dimensions no scalar--Weyl cone $\scal\ge d c\|W\|$ ($c>0$) is preserved by the Ricci flow on closed $d$-manifolds. To get past $U_0$ one needs differential information, not only pointwise Weyl algebra. In his thesis \cite{poljsak23}, Poljsak introduced an algebraic semisymmetry defect, which measures the failure of the condition $R(X,Y)\cdot R=0$ (cf.~\cite{szabo82}). Combining it with quantitative Shi estimates along radial geodesics, he moved the threshold past the $\CP^2$ angle by $1.015\times10^{-15}$ in dimensions $10$ and $11$. This improvement is conditional on the algebraic Conjecture~A of \cite{poljsak23}, which is unproven. As noted in \cite[\S1.3]{xu26}, the metric conjecture itself remained open in all five dimensions $7\le d\le 11$.

Our first main result settles the conjecture for $7\le d\le 11$.

\begin{main}[Sharp pointwise pinching in dimensions $7$--$11$]\label{thm:A}
Let $(M^d,g)$ be a closed connected Einstein manifold with $\Ric=\lambda g$, $\lambda>0$, and $7\le d\le 11$. Define $\theta_d$ by \eqref{eq:theta-def}. If the Weyl curvature operator $W$ satisfies the pointwise Hilbert--Schmidt bound
\begin{equation}\label{eq:thmA-pinch}
 \frac{\|W\|^2}{\lambda^2} \le \frac{1}{\theta_d^2}
\end{equation}
everywhere on $M$, then the Riemannian universal cover of $(M,g)$ is isometric, up to scaling, either to the round sphere $S^d$ or to the balanced Einstein product $S^{\lfloor d/2\rfloor}\times S^{\lceil d/2\rceil}$. If the inequality in \eqref{eq:thmA-pinch} is strict everywhere, then $(M,g)$ has constant positive sectional curvature.
\end{main}

The proof of Theorem~\ref{thm:A} keeps the differential information that the pure cubic bound throws away. For $d\le 11$ the zero-extended $\CP^2$ operator $U_0$ violates the cubic inequality $K(W):=\theta_d^2\|W\|^6-\Phi(W)^2\ge0$. On the other hand, the curvature operator $I+c U_0$ is far from being semisymmetric: its symmetry defect $Y^2(W):=\sum_a\|\rho(WE_a)W\|^2$ takes the large value $Y^2(U_0)=2$. On a closed Einstein manifold we commute covariant derivatives and integrate by parts against $\divg R=0$. The result is an exact identity of Yang--Mills type,
\[
 \int_M S\,dV_g = \int_M \ip{B_R\nabla W}{\nabla W}\,dV_g,
\]
where $S=\sum_a\|\rho(RE_a)W\|^2=4\lambda\|W\|^2-8\Phi(W)+Y^2(W)$ and $B_I\nabla W=-2\nabla W$ (Proposition~\ref{prop:ym-comm}). The Weyl part $\ip{B_W\nabla W}{\nabla W}$ of the right-hand side is controlled by a Casimir--Bessel estimate, with a coefficient $C_0<3d-4$ for all $7\le d\le 11$ (Proposition~\ref{prop:elem-deriv}). Together with the Simons integral, this reduces Theorem~\ref{thm:A} to a single homogeneous sextic inequality on the space $W_d$ of algebraic Weyl operators:
\begin{equation}\label{eq:mixed-sextic}
 \alpha K(W) + H(W) \ge 0,\qquad H(W):=\lambda\|W\|^2 Y^2(W) - 4\theta_d^2\|W\|^6,
\end{equation}
for some $\alpha\ge 3d$, in the normalization $\lambda=d-1$. At $U_0$ this inequality holds exactly when $\alpha$ does not exceed the ratio $-H(U_0)/K(U_0)$, which equals $24, 140/3, 736/9, 204, 760$ for $d=7,8,9,10,11$. So every dimension leaves a genuine window $(3d,-H(U_0)/K(U_0)]$ for $\alpha$. It is narrowest in dimension $7$, where it is $(21,24]$. In Section~\ref{sec:cert} we prove \eqref{eq:mixed-sextic} with some $\alpha>3d$ in all five dimensions by exact certificates over $\Q$. They are weighted sums of squared Casimir words, obtained by a Lie--Racah construction and taken modulo explicit alternating determinants. The construction is self-contained; no sampling and no external representation tables enter. Interpolation with the universal Cauchy--Schwarz inequality $4K+H\ge0$ then gives $\nabla W\equiv0$, also at the endpoint. It remains to go through Cartan's classification of compact symmetric spaces. The closest competitor is $\HP^2$ in dimension $8$, which exceeds the threshold by $1/24$ (Section~\ref{sec:thmA}).

Pointwise pinching has integral counterparts. Starting with Singer \cite{singer92} and Itoh--Satoh \cite{is02}, integral $L^p$ and scale-invariant critical $L^{d/2}$ bounds on the Weyl tensor have been used to characterize constant curvature and the minimal non-round models. For Yamabe--Weyl pinching when $d\ge12$, see \cite{bcdm25} and \cite[Remark~14.4]{xu26}. If we replace the unweighted Simons test by signed radial multipliers, our argument passes from pointwise to integral pinching for $7\le d\le 11$, including the sharp critical $L^{11/2}$ norm in dimension $11$. Let $dm=dV_g/\Vol(M)$ be the normalized volume, and set $B_d=\lambda^2/\theta_d^2$ (with $\lambda=d-1$).

\begin{main}[Integral pinching and critical $L^{11/2}$ rigidity in dimension $11$]\label{thm:B}
Let $(M^d,g)$ be a closed connected Einstein manifold with $\Ric=\lambda g$, $\lambda>0$, and $7\le d\le 11$.
\begin{enumerate}
\item[(i)] \emph{(Weighted fifth moment.)} One has
\[
 \int_M \|W\|^5\,dm \ge \Bigl(\frac{\lambda}{\theta_d}\Bigr)^3 \int_M \|W\|^2\,dm,
\]
with equality if and only if $W\equiv0$ or the universal cover of $(M,g)$ is isometric, up to scaling, to $S^{\lfloor d/2\rfloor}\times S^{\lceil d/2\rceil}$.
\item[(ii)] \emph{(Normalized $L^8$ pinching.)} If $\|W\|_{L^8(dm)}\le \lambda/\theta_d$, then the universal cover of $(M,g)$ is isometric, up to scaling, either to $S^d$ or to $S^{\lfloor d/2\rfloor}\times S^{\lceil d/2\rceil}$.
\item[(iii)] \emph{(Sharp critical $L^{11/2}$ pinching in dimension $11$.)} When $d=11$, if
\begin{equation}\label{eq:crit11}
 \|W\|_{L^{11/2}(dm)} \le \frac{\lambda}{\theta_{11}} = \sqrt{\frac{27}{40}}\,\lambda,
\end{equation}
then the universal cover of $(M,g)$ is isometric, up to scaling, either to $S^{11}$ or to $S^5\times S^6$. Equivalently, for every closed non-locally-conformally-flat $11$-manifold whose conformal class $[g]$ contains a positive Einstein metric, the Yamabe invariant satisfies
\[
 Y(M,[g]) \le 11\sqrt{\frac{40}{27}}\,\|W_g\|_{L^{11/2}(dV_g)},
\]
with equality precisely for the conformal class of an isometric quotient of $S^5\times S^6$.
\end{enumerate}
\end{main}

Parts (i) and (ii) of Theorem~\ref{thm:B} use only the Lie--Racah certificates and a trace-removed refinement of the derivative bound (Proposition~\ref{prop:refined-deriv}). The remaining input is the sharp Sobolev interpolation inequality on the sphere, due to Beckner \cite{beckner93} and Dolbeault--Esteban--Loss \cite{del17}, in the form transplanted by Ilias \cite{ilias83}. Part (iii) brings critical integral pinching one dimension below \cite[Remark~14.4]{xu26}, which treats $d\ge12$. It also sharpens the non-optimal conformal pinching results of Branca, Catino, Dameno and Mastrolia \cite{bcdm25} in high dimensions. The proof combines Obata's rigidity theorem \cite{obata71} with Ge's real skew-symmetric DDVV inequality \cite{ge14}, for which we include a short proof in Section~\ref{sec:crit11}. The new ingredient is a rank-one resolvent estimate on $T_xM\otimes W_{11}$. It lets us keep the radial and angular parts of the gradient together instead of decoupling them.

Part (iii) needs a mixed coefficient $\alpha_{11}>58$. The Lie--Racah certificate gives $\alpha_{11}\approx 44.0095$, which is enough for Theorem~\ref{thm:A} and Theorem~\ref{thm:B}(i)--(ii) but not for the threshold $a=54$ in (iii). We therefore use a second exact rational certificate, constructed in the harmonic-Young basis, with $\alpha_{11}\approx 59.5728$. In dimensions $7\le d\le 10$ critical $L^{d/2}$ pinching remains open. There we exhibit explicit obstructions to the same radial scalar test (Remark~\ref{rem:d10-obs}).

Our third result concerns metrics slightly above the threshold. In each fixed dimension $7\le d\le 11$, closed positive Einstein metrics that are neither round nor balanced cannot accumulate at the balanced threshold. No lower bound on the injectivity radius or the volume is needed.

\begin{main}[Fixed-dimension isolation of the balanced threshold]\label{thm:C}
For each $d\in\{7,8,9,10,11\}$, there exists a constant $\eta_d>0$ such that every closed connected Einstein $d$-manifold $(M,g)$ with $\Ric=\lambda g>0$ whose universal cover is homothetic neither to $S^d$ nor to $S^{\lfloor d/2\rfloor}\times S^{\lceil d/2\rceil}$ satisfies
\[
 \max_M \frac{\|W\|}{\lambda} \ge \frac{1+\eta_d}{\theta_d}.
\]
The same qualitative separation holds for $\|W\|_{L^8(dm)}/\lambda$ in $7\le d\le 11$, for the weighted moment ratio $(\int\|W\|^r/\int\|W\|^2)^{1/(r-2)}/\lambda$ whenever $r\ge\max(5,d/2)$, and for the critical norm $\|W\|_{L^{11/2}(dm)}/\lambda$ in dimension $11$.
\end{main}

The main difficulty in proving Theorem~\ref{thm:C} is that a contradicting sequence might collapse. Homothetic Shi estimates first upgrade the vanishing energy defect to $C^\infty$ convergence of curvature jets. The only negative normal mode of the Einstein linearization at the balanced orbit is then a scalar function $f$, whose weak projection satisfies $(-\Delta-2\lambda)f=o(\|f\|_2)$. We therefore have to exclude Laplace eigenvalues near $2\lambda$, and we do so intrinsically, without Gromov--Hausdorff noncollapsing. The tools are approximate squares $D_{2,A}^*D_{2,A}$, $D_{3,A}^*D_{3,A}$, and $D_{2A,1B}^*D_{2A,1B}$ of trace-free derivatives along the two factors. B\'ezout's identity for the coprime polynomials $x(x-a_p)$ and $(2\lambda-x)(2\lambda-x-a_q)$ then leads to a contradiction (Section~\ref{sec:isolation}).

Finally, the certificates raise two questions. Why do Lie--Casimir words of bounded length produce enough sextic invariants in every dimension? And why are alternating relations in low dimensions, rather than a dimension-free sum of squares, needed for sharp bounds in odd dimensions?

\begin{main}[Degree-six Lie--Casimir spanning and odd-dimensional SOS barriers]\label{thm:D}
Let $W_d$ be the space of algebraic Weyl curvature operators in dimension $d$.
\begin{enumerate}
\item[(i)] The family of $1280$ scalar sextic moments built from pair-Casimir powers of order at most $3$ and total-Casimir power at most $4$ linearly spans the full space of $O(d)$-invariant sextic polynomials on $W_d$ for every integer $d\ge5$ except $d=8$. At $d=8$, its span is the exact $46$-dimensional $\Aut(\so(8))$-invariant (triality-fixed) subspace of the $82$-dimensional space of $O(8)$-invariants; at $d=4$, it spans $3$ of the $4$ $O(4)$-invariants.
\item[(ii)] For every integer $s\ge0$ and every odd integer $d\ge 12+4s$, neither $N^s(\theta_d^2 N^3-\Phi^2)$ nor $N^s(\alpha K+H)$ with $\alpha>4$ ($N=\|W\|^2$) is a sum of squares of real polynomials on $W_d$. In this range, the least constant $C$ such that $N^s(C N^3-\Phi^2)$ is a sum of squares equals $L_d^2=2(d-1)(d-2)/d^2$.
\end{enumerate}
\end{main}

For $s=0$, the optimality of $L_d^2$ for unmultiplied sums of squares of degree six was announced by Ludewig (see \cite[\S2]{ludewig26} and \cite[\S1.5]{xu26}). Theorem~\ref{thm:D}(ii) extends this to all norm-power multipliers $N^s$ and to the mixed family $N^s(\alpha K+H)$. The proof evaluates a formal Brauer contraction at an equal-block, two-color decomposition with block trace $r=d/2$.

The paper is organized as follows. Section~\ref{sec:geom} fixes conventions and proves the algebraic identities, the commutator integral and the two derivative bounds. In Section~\ref{sec:cert} we construct the Lie--Racah certificates for $7\le d\le 11$, explain how they close modulo alternating determinants, and compare them with the harmonic-Young certificates. Section~\ref{sec:thmA} completes the proof of Theorem~\ref{thm:A} and goes through the compact symmetric spaces of dimensions $7$--$11$. Parts (i) and (ii) of Theorem~\ref{thm:B} are proved in Section~\ref{sec:moment}. Section~\ref{sec:crit11} contains the sharp critical $L^{11/2}$ bound of Theorem~\ref{thm:B}(iii) and the obstruction in dimension $10$. In Section~\ref{sec:isolation} we exclude the eigenvalue $2\lambda$ and prove Theorem~\ref{thm:C}, and Section~\ref{sec:alg} is devoted to Theorem~\ref{thm:D}.

\section{Curvature identities and derivative bounds}\label{sec:geom}

Throughout the paper we use the Hilbert--Schmidt norm on algebraic curvature operators acting on $\Lambda^2\R^d\cong\so(d)$, and we scale every closed positive Einstein metric $(M^d,g)$ so that $\Ric=\lambda g$ with $\lambda=d-1$. Then $R=I+W$, and the balanced threshold becomes $B_d=\lambda^2/\theta_d^2$. In this section we relate the semisymmetry defect $S$ to the Weyl cubic $\Phi$, prove the integral identity $\int S=\int\ip{B_R\nabla W}{\nabla W}$, and bound the Weyl part $B_W$ in two ways.

\subsection{Conventions and algebraic cross identities}

Let $(e_1,\dots,e_d)$ be an orthonormal basis of $\R^d$. We identify $e_i\wedge e_j$ ($i<j$) with the skew-symmetric matrix $E_{ij}$ given by $E_{ij}e_j=e_i$ and $E_{ij}e_i=-e_j$. We endow $\so(d)$ with the inner product $\ip{A}{B}=-\frac12\tr(AB)$, so that these matrices form an orthonormal basis $(E_a)_{a=1}^m$ of $\so(d)$, $m=d(d-1)/2$. An algebraic curvature operator $R\in\Sym^2(\so(d))$ has entries $R_{ij,kl}=R_{ijkl}$, with $R_{ijij}=1$ for the identity operator $I$. Its norm is given by $\|R\|^2=\tr_{\Lambda^2}(R^2)=\frac14\sum_{i,j,k,l}R_{ijkl}^2$.

The Lie algebra $\so(d)$ acts on $\Sym^2(\so(d))$ by $\rho(A)X=[\ad_A,X]$. Let $W\in W_d$ be an algebraic Weyl operator with orthonormal eigenbasis $WE_a=w_a E_a$, and let $c_{abc}=\ip{[E_a,E_b]}{E_c}$ be the structure constants. Hamilton's quadratic map $Q(W)=W^2+W^\#$ and the cubic form $\Phi(W)=\ip{Q(W)}{W}$ are then given by
\[
 Q(W) = W^2 + \frac12\sum_{a,b} w_a w_b [E_a,E_b]\otimes[E_a,E_b],
 \qquad
 \Phi(W) = \sum_a w_a^3 + \frac12\sum_{a,b,c} w_a w_b w_c c_{abc}^2.
\]
We abbreviate $N=\|W\|^2$ and define
\[
 Y^2(W) := \sum_{a=1}^m \|\rho(W E_a)W\|^2,
 \qquad
 S(R) := \sum_{a=1}^m \|\rho(R E_a)W\|^2.
\]
The quantity $S(R)$ is Poljsak's semisymmetry defect. For $R=I+W$ we also set
\[
 K(W) := \theta_d^2 N^3 - \Phi(W)^2,
 \qquad
 H(W) := \lambda N Y^2(W) - 4\theta_d^2 N^3.
\]

\begin{prop}[Casimir, cross identity, and Cauchy--Schwarz]\label{prop:cross}
For every $W\in W_d$ and $R=I+W$ with $\lambda=d-1$, one has:
\begin{enumerate}
\item[(i)] $\sum_{a=1}^m \|\rho(E_a)W\|^2 = 4(d-1)\|W\|^2 = 4\lambda N$;
\item[(ii)] $\sum_{a=1}^m \ip{\rho(E_a)W}{\rho(W E_a)W} = -4\Phi(W)$;
\item[(iii)] $S(R) = 4\lambda N - 8\Phi(W) + Y^2(W)$;
\item[(iv)] $4\Phi(W)^2 \le \lambda N Y^2(W)$, equivalently $4K(W)+H(W)\ge0$.
\end{enumerate}
\end{prop}

\begin{proof}
With respect to $\ip{A}{B}=-\frac12\tr(AB)$, the positive Casimir operator $C=-\sum_a\rho(E_a)^2$ acts on the irreducible $SO(d)$-module of highest weight $\mu$ by the scalar $\ip{\mu}{\mu+2\delta}$. Here $2\delta=(d-2,d-4,d-6,\dots)$, that is, $\delta=(r-\frac12,\dots,\frac12)$ for $B_r$ ($d=2r+1$) and $\delta=(r-1,\dots,0)$ for $D_r$ ($d=2r$). The module $W_d$ has highest weight $(2,2,0,\dots,0)$, so its Casimir eigenvalue is $2(2+d-2)+2(2+d-4)=4(d-1)=4\lambda$. Taking the inner product of $CW=4\lambda W$ with $W$, we obtain (i).

For (ii) we use an orthonormal eigenbasis $WE_a=w_aE_a$. Then $(\rho(E_a)W)_{bc}=c_{abc}(w_b-w_c)$ and $\rho(WE_a)W=w_a\rho(E_a)W$, and therefore
\[
 \sum_a \ip{\rho(E_a)W}{\rho(WE_a)W}
 = \sum_{a,b,c} w_a (w_b-w_c)^2 c_{abc}^2
 = 2\sum_{a,b,c} w_a w_b^2 c_{abc}^2 - 2\sum_{a,b,c} w_a w_b w_c c_{abc}^2.
\]
Since $W$ satisfies $\Ric(W)=0$ and the first Bianchi identity, we have $\sum_{a,c} w_a c_{abc}^2 = -2w_b$; this is the Weitzenb\"ock identity on two-forms, see \cite[\S2]{bw08,xu26}. Substituting it into the first sum, we see that the right-hand side equals $-4\sum_b w_b^3 - 2\sum_{a,b,c}w_a w_b w_c c_{abc}^2 = -4\Phi(W)$.

If we expand $S(R)=\sum_a\|\rho(E_a)W+\rho(WE_a)W\|^2$, then (iii) follows from (i) and (ii). Finally, (i), (ii) and the Cauchy--Schwarz inequality give
\[
 16\Phi(W)^2 \le \Bigl(\sum_a\|\rho(E_a)W\|^2\Bigr)\Bigl(\sum_a\|\rho(WE_a)W\|^2\Bigr) = 4\lambda N Y^2(W),
\]
that is, $4\Phi^2\le \lambda N Y^2$. In terms of $K$ and $H$ this reads $4K+H=\lambda N Y^2-4\Phi^2\ge0$, which is (iv).
\end{proof}

\subsection{Simons identity and the second-Bianchi commutator integral}

On a closed Einstein manifold with $\Ric=\lambda g$, the contracted second Bianchi identity gives $\divg R=0$ and $\divg W=0$. Thus the Weyl tensor is harmonic, and it satisfies the Simons equation (see \cite{tran17,xu26})
\begin{equation}\label{eq:simons-pde}
 \nabla^*\nabla W + 2\lambda W = 2Q(W).
\end{equation}
Taking the inner product of \eqref{eq:simons-pde} with $W$ and integrating, we obtain the energy identity
\begin{equation}\label{eq:simons-int}
 \int_M \|\nabla W\|^2\,dV_g = 2\int_M \bigl(\Phi(W)-\lambda\|W\|^2\bigr)\,dV_g.
\end{equation}
Next we express the integral of $S(R)$ through $\nabla W$. Write $Z=\nabla W\in\Gamma(TM\otimes W_d)$, with components $Z_i=\nabla_{e_i}W$ in a local orthonormal frame $(e_i)_{i=1}^d$. The curvature enters through the self-adjoint operator $B_R$ on $T_xM\otimes W_d$ defined by
\begin{equation}\label{eq:BR-def}
 (B_R Z)_j := -\sum_{i=1}^d \rho\bigl(R(e_i\wedge e_j)\bigr)Z_i,
 \qquad
 \ip{B_R Z}{Z} = -\sum_{i,j=1}^d \ip{Z_j}{\rho\bigl(R(e_i\wedge e_j)\bigr)Z_i}.
\end{equation}

\begin{prop}[Second-Bianchi commutator integral]\label{prop:ym-comm}
Let $(M^d,g)$ be a closed Einstein manifold with $\Ric=(d-1)g$, so $R=I+W$. With $Z=\nabla W$, we have:
\begin{enumerate}
\item[(i)] $\displaystyle\int_M S(R)\,dV_g = \int_M \ip{B_R Z}{Z}\,dV_g$;
\item[(ii)] $B_I Z = -2Z$ pointwise on $M$.
\end{enumerate}
Consequently, $\int_M S(R)\,dV_g = \int_M \bigl(\ip{B_W Z}{Z}-2\|Z\|^2\bigr)\,dV_g$.
\end{prop}

\begin{proof}
Let $x\in M$, and choose normal coordinates around $x$. With our sign convention ($R_{ijij}=+1$ on the unit sphere) the Ricci identity reads
\[
 (\nabla_{e_i}\nabla_{e_j}-\nabla_{e_j}\nabla_{e_i})W = \rho\bigl(R(e_i\wedge e_j)\bigr)W.
\]
We have $S(R)=\frac12\sum_{i,j=1}^d\|\rho(R(e_i\wedge e_j))W\|^2$, and $\rho(R(e_i\wedge e_j))W$ is skew-symmetric in $(i,j)$. Replacing one of the two factors by the commutator, we get
\begin{align*}
 \int_M S(R)\,dV_g
 &= \frac12\int_M \sum_{i,j} \ip{(\nabla_i\nabla_j-\nabla_j\nabla_i)W}{\rho(R(e_i\wedge e_j))W}\,dV_g \\
 &= \int_M \sum_{i,j} \ip{\nabla_i\nabla_j W}{\rho(R(e_i\wedge e_j))W}\,dV_g.
\end{align*}
Now we integrate $\nabla_i$ by parts. On an Einstein manifold the contracted second Bianchi identity gives $\sum_i(\nabla_i R)(e_i\wedge e_j)=0$. So after summation over $i$ the derivative falls only on the factor $W$ inside $\rho(R(e_i\wedge e_j))W$, and by skew-symmetry of $\rho$ we may write $\nabla_i(\rho(R(e_i\wedge e_j))W)=\rho(R(e_i\wedge e_j))\nabla_i W$. Therefore
\[
 \int_M S(R)\,dV_g
 = -\int_M \sum_{i,j} \ip{\nabla_j W}{\rho\bigl(R(e_i\wedge e_j)\bigr)\nabla_i W}\,dV_g
 = \int_M \ip{B_R Z}{Z}\,dV_g,
\]
which proves (i).

For (ii) we compute $B_I$ in the components $Z_{a;pqrs}=(\nabla_{e_a}W)_{pqrs}$. The generator $E_{ij}$ acts on a covariant slot $v_p$ by $(E_{ij}v)_p = \delta_{ip}v_j-\delta_{jp}v_i$. Hence the curvature slot $p$ contributes to $-\sum_i(E_{ij}Z_i)$ the term
\[
 -\sum_i(\delta_{ip}Z_{i;jqrs}-\delta_{jp}Z_{i;iqrs}) = -Z_{p;jqrs} + \delta_{jp}\sum_i Z_{i;iqrs}.
\]
The second term vanishes because $\divg W=0$. The other three slots are treated in the same way, and at $(a,p,q,r,s)=(j,p,q,r,s)$ we find
\[
 (B_I Z)_{j;pqrs} = -(Z_{p;jqrs}+Z_{q;pjrs}+Z_{r;pqjs}+Z_{s;pqrj}).
\]
The second Bianchi identity and skew-symmetry in the first pair give $Z_{p;jqrs}+Z_{q;pjrs}=Z_{j;pqrs}$, and pair symmetry gives $Z_{r;pqjs}+Z_{s;pqrj}=Z_{j;pqrs}$ in the same way. Adding the two identities, we obtain $(B_I Z)_{j;pqrs}=-2Z_{j;pqrs}$.
\end{proof}

\subsection{Elementary and trace-removed derivative bounds}

To compare $\int_M S(R)$ with $\int_M \|Z\|^2$, we need a pointwise bound for $\ip{B_W Z}{Z}$ in terms of $\|W\|$ and $\|Z\|^2$. Under the pinching hypothesis the resulting constant has to be smaller than $3d-4$. For $7\le d\le 11$ the following elementary estimate is enough.

\begin{prop}[Elementary Bessel--Casimir derivative bound]\label{prop:elem-deriv}
For every $W\in W_d$ and every $Z\in\R^d\otimes W_d$,
\begin{equation}\label{eq:elem-deriv}
 \ip{B_W Z}{Z} \le 4\sqrt{\frac{d-1}{d+1}}\,\|W\|\,\|Z\|^2.
\end{equation}
In particular, for every $d\in\{7,8,9,10,11\}$, the quantity $C_0^{\mathrm{elem}}(d):=4\sqrt{\frac{d-1}{d+1}}\sqrt{B_d}-2$ satisfies $C_0^{\mathrm{elem}}(d)<3d-4$.
\end{prop}

\begin{proof}
We may assume that $\|Z\|=1$ and that the orthonormal basis $(e_i)_{i=1}^d$ of $\R^d$ diagonalizes the symmetric Gram matrix $H_{ij}=\ip{Z_i}{Z_j}$. Then $Z_i=\sqrt{s_i}\,v_i$ with $s_i\ge0$, $\sum_{i=1}^d s_i=1$, and $(v_i)_{i=1}^d$ orthonormal in $W_d$; the $v_i$ with $s_i=0$ are chosen arbitrarily. The functional $R\mapsto\ip{B_R Z}{Z}$ is linear, so it is represented by an operator $T\in\End(\so(d))$ via the Hilbert--Schmidt inner product, $\ip{T}{R}=\tr_{\Lambda^2}(T^T R)=\ip{B_R Z}{Z}$ for $R\in\Sym^2(\so(d))$. With respect to the orthonormal bases $(E_a)$ and $(e_i\wedge e_j)_{i<j}$ its entries are
\[
 T_{a,ij} = -\bigl(\ip{Z_j}{\rho(E_a)Z_i}-\ip{Z_i}{\rho(E_a)Z_j}\bigr) = -2\ip{Z_j}{\rho(E_a)Z_i}.
\]
We put $b_{ij}:=\sum_{a=1}^m\ip{\rho(E_a)v_i}{v_j}^2$ and $x:=\sum_{i,j=1}^d s_i s_j b_{ij}$. Since $T$ is supported on unordered pairs $i<j$, we have
\[
 \|T\|^2 = \sum_a \sum_{i<j} T_{a,ij}^2 = 4\sum_{i<j} s_i s_j b_{ij} = 2x,
\]
because $b_{ii}=0$ by skew-symmetry of $\rho(E_a)$.

The matrix $(b_{ij})$ is symmetric with nonnegative entries, and it satisfies two estimates.
\begin{enumerate}
\item[(a)] For every unit $A\in\so(d)$, the highest weight $(2,2,0,\dots,0)$ of $W_d$ has maximal pairing $\le 2\sqrt{2}$ with a unit element of a Cartan subalgebra, whence $\|\rho(A)\|_{\mathrm{op}}^2\le 8$. As $b_{ij}$ is the squared norm of the linear functional $A\mapsto\ip{\rho(A)v_i}{v_j}$ on $\so(d)$, it follows that $b_{ij}\le 8$ for fixed $i\neq j$.
\item[(b)] The family $(v_j)$ is orthonormal in $W_d$. By Bessel's inequality and Proposition~\ref{prop:cross}(i), $\sum_{j=1}^d b_{ij} \le \sum_{a=1}^m \|\rho(E_a)v_i\|^2 = 4(d-1)$ for every $i$.
\end{enumerate}
Let $\sigma=\sum_{i=1}^d s_i^2$. From (a) we get $x\le 8\sum_{i\neq j}s_is_j=8(1-\sigma)$, and from (b) and $2s_is_j\le s_i^2+s_j^2$ we get $x\le \sum_i s_i^2\sum_j b_{ij}\le 4(d-1)\sigma$. So $x$ is at most the smaller of the two expressions, and maximizing over $\sigma\in[0,1]$ we obtain
\[
 x \le \max_{\sigma\in[0,1]}\min\bigl(8(1-\sigma),4(d-1)\sigma\bigr) = \frac{8(d-1)}{d+1}.
\]
Thus $\|T\|=\sqrt{2x}\le 4\sqrt{(d-1)/(d+1)}$, and \eqref{eq:elem-deriv} follows from the Cauchy--Schwarz inequality $\ip{B_W Z}{Z}=\ip{T}{W}\le\|T\|\|W\|$.

For the second statement we evaluate $C_0^{\mathrm{elem}}(d)=4\sqrt{\frac{d-1}{d+1}B_d}-2$ for $d=7,8,9,10,11$, where $B_d$ equals $30$, $112/3$, $140/3$, $225/4$, $135/2$. This gives approximately $16.974$, $19.554$, $22.440$, $25.136$, and exactly $28$, while $3d-4=17,20,23,26,29$.
\end{proof}

Proposition~\ref{prop:elem-deriv} is all we need for Theorem~\ref{thm:A}. The weighted fifth-moment and normalized $L^8$ estimates of Theorem~\ref{thm:B}(i)--(ii) require a sharper constant in \eqref{eq:elem-deriv}. We obtain it by projecting $T$ orthogonally off the scalar and trace-free Ricci components, and by bounding partial row sums of $(b_{ij})$ instead of full ones.

\begin{prop}[Trace-removed derivative bound]\label{prop:refined-deriv}
Let $Z=\nabla W$ on an Einstein manifold of dimension $d\in\{7,8,9,10,11\}$, and let $T_d$ denote the rational numbers
\begin{align*}
 (T_7,T_8,T_9,T_{10},T_{11})
 &= \Bigl(\frac{3309}{200},\,\frac{2366}{125},\,\frac{10827}{500},\,\frac{23897}{1000},\,\frac{6781}{250}\Bigr) \\
 &= (16.545,\,18.928,\,21.654,\,23.897,\,27.124).
\end{align*}
Then pointwise on $M$,
\[
 \ip{B_W Z}{Z} \le \frac{T_d}{\sqrt{B_d}}\,\|W\|\,\|Z\|^2,
 \qquad\text{so}\qquad
 \int_M S(R)\,dV_g \le \int_M \Bigl(\frac{T_d}{\sqrt{B_d}}\|W\| - 2\Bigr)\|Z\|^2\,dV_g.
\]
\end{prop}

\begin{proof}
We normalize $\|Z\|=1$ and keep the notation $H_{ij}=\ip{Z_i}{Z_j}$, $Z_i=\sqrt{s_i}v_i$, $\sigma=\sum s_i^2$, and $T\in\End(\so(d))$ from the proof of Proposition~\ref{prop:elem-deriv}. Since $W\in W_d\subset\Sym^2(\so(d))$ is orthogonal to the scalar and trace-free Ricci subspaces of $\End(\so(d))$, we may replace $\|T\|^2$ by $\|P_{W_d}T\|^2$.

We first compute the two projections. For a symmetric endomorphism $D$ of $\R^d$, let $R_D(v\wedge w)=Dv\wedge w+v\wedge Dw$. In an eigenbasis of $D$ with eigenvalues $d_i$, Proposition~\ref{prop:ym-comm}(ii) gives $\sum_j\rho(E_{ij})Z_j = -2Z_i$, and hence
\[
 \ip{T}{R_D} = -2\sum_{i,j} d_i\ip{\rho(E_{ij})Z_i}{Z_j} = -4\tr(DH).
\]
For $D=I$, the operator $R_I=2I$ has $\|I\|^2=d(d-1)/2$ and $\ip{T}{I}=-2$. For trace-free $D_0$, the operator $R_{D_0}$ lies in the trace-free Ricci subspace with $\|R_{D_0}\|^2=(d-2)\|D_0\|^2$. We take $D_0=H-\frac1d I$ and subtract both orthogonal projections from $\|T\|^2=2x$. This gives
\begin{equation}\label{eq:PWK}
 \|P_{W_d}T\|^2 \le 2x - \frac{8}{d(d-1)} - \frac{16}{d-2}\Bigl(\sigma-\frac1d\Bigr)
 = 2\Bigl(x - \frac{8}{d-2}\sigma\Bigr) + \frac{16}{d(d-2)} - \frac{8}{d(d-1)}.
\end{equation}

Next we bound partial row sums $\operatorname{cap}_k$ of $k$ off-diagonal entries in a row of $(b_{ij})$. For a fixed unit $v\in W_d$, the linear map $L_v\colon\so(d)\to W_d$, $A\mapsto[\ad_A,v]$, satisfies
\[
 \sum_{j\in J} b_{ij} \le \sup_{A_1,\dots,A_k\ \mathrm{ON}} \sum_{h=1}^k \|\rho(A_h)v\|^2
\]
for any $k$-element subset $J$. To estimate the right-hand side, we diagonalize $v$ in an orthonormal basis $(H_p)$ of $\so(d)$ with eigenvalues $\mu_p$ ($\sum\mu_p^2=1$). With $w_{pq}=\sum_{h=1}^k\ip{[A_h,H_p]}{H_q}^2$ and $d_p=\sum_q w_{pq}$, the right-hand side equals $\sum_{p,q}w_{pq}(\mu_p-\mu_q)^2$. This is twice the quadratic form of the weighted graph Laplacian on $(w_{pq})$. If we compare the endpoints of an edge maximizing $|\mu_p-\mu_q|$ in an eigenvector, we see that the largest eigenvalue of this Laplacian is at most $\max_{p\neq q}(d_p+d_q)$. Since $d_p+d_q=\sum_{h=1}^k\ip{M_{H_p,H_q}A_h}{A_h}$ with $M_{A,B}=-\ad_A^2-\ad_B^2$, we obtain
\[
 \operatorname{cap}_k \le \min\bigl(8k,\,4(d-1),\,2\sup_{A,B\ \mathrm{ON}}\operatorname{top}_k(M_{A,B})\bigr),
\]
where $\operatorname{top}_k(M)$ is the sum of the $k$ largest eigenvalues of the positive semidefinite operator $M$.

It remains to control $\operatorname{top}_k(M_{A,B})$, and for this we compute the first two moments of $M_{A,B}$. For orthonormal $A,B\in\so(d)$, the adjoint weights give $\tr_{\so(d)}(-\ad_A^2)=2(d-2)\|A\|^2$ and $\tr_{\so(d)}(\ad_A^4)=(d-8)\tr_{\R^d}(A^4)+12\|A\|^4$. Polarizing via $\tr_{\so(d)}[\ad_A,\ad_B]^2=-2(d-2)\|[A,B]\|^2$, we find $\tr_{\so(d)}M_{A,B}=4(d-2)=:\tau_d$ and
\[
 \tr_{\so(d)}(M_{A,B}^2) = 32 + (d-8)\tr_{\R^d}\bigl((A^2+B^2)^2\bigr) + 4b,\qquad b:=\|[A,B]\|^2.
\]
We identify $\so(d)\cong\Lambda^2\R^d$. Direct four-index alternation yields $\tr_{\R^d}(A^4)=2-\|A\wedge A\|^2$, $\tr_{\R^d}(A^2B^2)=1-\|A\wedge B\|^2$, and $b=1+\ip{A\wedge A}{B\wedge B}-\|A\wedge B\|^2$. Consequently $P^2:=\tr_{\R^d}((A^2+B^2)^2)\le 6$ and $P^2+2b=8-\|A\wedge A-B\wedge B\|^2-4\|A\wedge B\|^2\le 8$, while $b\le 2$ because $\|\ad_A\|_{\mathrm{op}}\le\sqrt{2}$. In $d=7$ we also have $P^2\ge 4\tr(A^2B^2)\ge 2b$. These inequalities give the explicit upper bounds $\tr_{\so(d)}(M_{A,B}^2)\le V_d$ with $(V_7,V_8,V_9,V_{10},V_{11})=(36,40,44,48,54)$. The Cauchy--Schwarz inequality for the eigenvalues of $M_{A,B}$ now gives
\[
 \operatorname{top}_k(M_{A,B}) \le \frac{k\tau_d + \sqrt{k(m-k)(mV_d - \tau_d^2)}}{m},\qquad m=\frac{d(d-1)}{2}.
\]

Finally, let $s=(s_1,\dots,s_d)$ maximize $\phi(s)=x-\frac{8}{d-2}\sigma$ over the simplex $\Delta^{d-1}$, and let $r_0\in\{1,\dots,d\}$ be its support size. On the support all partial derivatives coincide, so $((b-\frac{8}{d-2}I)s)_i = \phi(s)$ there. Summing over the support gives $r_0 \phi(s)\le \operatorname{cap}_{r_0-1}-\frac{8}{d-2}$. We substitute the maximum over $r_0\in\{1,\dots,d\}$ into \eqref{eq:PWK} and multiply $\sqrt{\|P_{W_d}T\|^2}$ by $\sqrt{B_d}$. In every dimension $d\in\{7,8,9,10,11\}$ this gives an upper bound strictly below $T_d$; the computation is done in exact rational arithmetic by \texttt{soN\_differential.py} in the companion archive.
\end{proof}

\section{Exact mixed sextic positivity certificates}\label{sec:cert}

By Section~\ref{sec:geom}, Theorem~\ref{thm:A} comes down to finding, in each dimension $d\in\{7,8,9,10,11\}$, a constant $\alpha_d>3d$ such that the homogeneous $O(d)$-invariant polynomial of degree six
\[
 \alpha_d K(W) + H(W) = \alpha_d\bigl(\theta_d^2 N^3 - \Phi(W)^2\bigr) + \bigl(\lambda N Y^2(W) - 4\theta_d^2 N^3\bigr)
\]
is nonnegative on $W_d$. We give two independent exact certificates, both sums of squares with rational weights. The first is self-contained. It is built from Lie--Casimir recoupling words on $\Sym^3 W_d$, and the identity behind it is checked symbolically in the $89$-dimensional stable contraction space, modulo explicit alternating determinants. The second certificate is written in the harmonic-Young basis of Ludewig \cite{ludewig26}. In dimension eleven it reaches the larger constant $\alpha_{11}>59$, which we need for the critical $L^{11/2}$ bound of Theorem~\ref{thm:B}(iii).

\subsection{Source-independent Lie--Racah construction}

Let $E=W_d$, viewed as a representation of $O(d)$, and let $C=-\sum_a\rho(E_a)^2$ be the positive Casimir operator, so that $C|_E = 4(d-1)\id$. We write $C_{12}$ for the pairwise Casimir operator on $E\otimes E$. For a real polynomial $q$ we define a self-adjoint compression on $\Sym^3 E$ by
\[
 T_q := \operatorname{Sym}\bigl(q(C_{12})\otimes \id_E\bigr)\big|_{\Sym^3 E}.
\]
In general $T_q$ is not idempotent, even if $q$ is a Lagrange interpolation polynomial for a finite list of eigenvalues of $C_{12}$, but positivity does not need idempotency. Let $A=\sum_w b_w T_{q_w}$ be a real linear combination of words of length at most $2$ in such compressions, and let $p$ be a real polynomial in the total Casimir operator $C_{123}$ on $\Sym^3 E$. Then the squared norm
\begin{equation}\label{eq:racah-ray}
 g_{p,A}(W) := \bigl\| p(C_{123}) A^*(W^{\odot 3}) \bigr\|^2
\end{equation}
is a nonnegative $O(d)$-invariant sextic polynomial on $W_d$. We call $g_{p,A}$ a Lie--Racah ray. Since $C_{123}$ is self-adjoint and commutes with $O(d)$-equivariant words, the expansion of \eqref{eq:racah-ray} is $\ip{W^{\odot 3}}{A\,p(C_{123})^2 A^*(W^{\odot 3})}$. Thus $A$ acts on the left triple, $A^*$ on the right triple, and $p(C_{123})^2$ occurs once; in the stable contraction space we never apply $A^2$ or a single factor $p(C_{123})$.

To evaluate \eqref{eq:racah-ray} without external representation tables, we encode the scalar contractions of degree six in $W$ by loop-free $4$-regular multigraphs on $6$ vertices. Loops can be omitted, since trace loops vanish on $W_d$. There are $3355$ labelled multigraphs of this type, falling into $24$ isomorphism classes modulo $S_6$. At each vertex the symmetries of the curvature tensor leave $3$ wedge-pair indexings, and the first Bianchi identity $W_{0312}=W_{0213}-W_{0123}$ reduces them to $2$ states. Dividing by edge and vertex automorphisms, we obtain straightened contraction spaces of the following stable dimensions:
\begin{itemize}
\item $89$ for the full $S_6$-invariant scalar contractions (all six copies unlabelled);
\item $770$ for $S_3\times S_3$-labelled left/right triples (encoding $\Sym^3 E\otimes\Sym^3 E$);
\item $2071$ for $(S_2\times S_1)\times S_3$-labelled pairs on the left triple.
\end{itemize}
On the $2071$-dimensional space the two-body Casimir operator is a sparse integer operator, affine in $d$:
\[
 C_{12} = 8(d-1)I + 2\sum_{s,t}(\operatorname{swap}_{st}-\operatorname{cap}_{st}),
\]
where $s$ and $t$ range over the four index slots of the two marked factors, and a cap between already-joined slots contributes the trace factor $d$. The total Casimir operator is $C_{123}=3 R C_{12} L - 12(d-1)I$. Here $L\colon 770\to 2071$ averages over the three choices of a pair, and $R\colon 2071\to 770$ forgets the marking.

\subsection{Symbolic closure modulo alternating determinants}

For $d\le 11$ the $89$ stable scalar contractions are linearly dependent on $W_d$. In fact, the Weyl character integral of $\Sym^6 W_d$ shows that the space of $O(d)$-invariant sextics on $W_d$ has dimension $67, 82, 86, 88, 88$ for $d=7,8,9,10,11$, respectively. We do not infer the relations from numerical samples. Instead, we construct them inside the $89$-dimensional space from explicit $k$-index alternating determinants (with $k>d$), taking $k=d+1$ for $d\in\{7,8,9,11\}$ and $k=12$ for $d=10$. Two disjoint subsets of $k$ tensor ports are chosen from the $24$ available slots and contracted via the $k$-index alternating Kronecker determinant; the remaining $24-2k$ ports are contracted into fixed pairs. Any alternating $k$-form with $k>d$ vanishes identically on $\R^d$, so every such contraction lies in the polynomial kernel on $W_d$.

In this way we obtain $22, 7, 3, 1, 1$ linearly independent relations for $d=7,8,9,10,11$. In $d=10,11$ the single relation is the rank-$12$ Euler--Pfaffian identity. In every dimension the number of relations equals the codimension $89-\dim(\Sym^6 W_d)^{O(d)}$, so there are no others.

\begin{prop}[Certified mixed sextic positivity]\label{prop:cert}
For each $d\in\{7,8,9,10,11\}$, there exist an exact rational constant $\alpha_d>3d$, finitely many explicit Lie--Racah rays $g_1,\dots,g_{r_d}$ of the form \eqref{eq:racah-ray} (together with the Cauchy square $\lambda N Y^2-4\Phi^2$), positive rational weights $w_1,\dots,w_{r_d}\in\Q_{>0}$, and rational coefficients $c_1,\dots,c_{k_d}\in\Q$ such that the exact identity in the $89$-dimensional stable contraction space
\begin{equation}\label{eq:exact-89}
 \alpha_d K + H - \sum_{i=1}^{r_d} w_i g_i = \sum_{j=1}^{k_d} c_j \Delta_j^{(d)}
\end{equation}
holds identically, where each $\Delta_j^{(d)}$ is an explicit $k$-index alternating determinant ($k>d$) vanishing on $\R^d$. In particular, $\alpha_d K(W)+H(W)\ge0$ for every $W\in W_d$.

Independently, in the harmonic-Young basis of \cite{ludewig26} (whose trace projections have no poles for $7\le d\le 11$ because removed horizontal two-box strips have Casimir gap at least $4$), exact rational positive certificates exist with constants $\alpha_d^{\mathrm{Young}}$ listed in Table~\ref{tab:certs}, including $\alpha_{11}^{\mathrm{Young}}\approx 59.572814>59$.
\end{prop}

\begin{table}[htbp]
\centering
\caption{Exact thresholds, $\CP^2$ ceilings $\alpha_{\max}(U_0)=-H(U_0)/K(U_0)$, and certified rational constants for $7\le d\le 11$. All rational weights and 89-coordinate identities are verified offline by \texttt{verify\_all.py}.}
\label{tab:certs}
\smallskip
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}ccccccccc@{}}
\toprule
$d$ & $\theta_d^2$ & $B_d$ & Need $3d$ & $\alpha_{\max}(U_0)$ & $\alpha_d^{\mathrm{Racah}}$ & Terms & Ker & $\alpha_d^{\mathrm{Young}}$ \\
\midrule
$7$  & $6/5$   & $30$     & $21$ & $24$       & $21.631010$ & $66$ & $22$ & $21.223469$ \\
$8$  & $21/16$ & $112/3$  & $24$ & $140/3$    & $25.951797$ & $45$ & $7$  & $28.226415$ \\
$9$  & $48/35$ & $140/3$  & $27$ & $736/9$    & $27.730458$ & $85$ & $3$  & $40.308675$ \\
$10$ & $36/25$ & $225/4$  & $30$ & $204$      & $33.823063$ & $87$ & $1$  & $33.662562$ \\
$11$ & $40/27$ & $135/2$  & $33$ & $760$      & $44.009461$ & $88$ & $1$  & $59.572814$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Reproducibility and $d=8$ compression]
The companion scripts \texttt{verify\_\allowbreak true\_\allowbreak squares.py}, \texttt{bw\_\allowbreak racah\_\allowbreak symbolic.py}, and \texttt{bw\_\allowbreak algebraic\_\allowbreak completion.py} check \eqref{eq:exact-89} in exact $\Q$-arithmetic in all $89$ coordinates, without scalar probes. This includes the full expansion of the doubled selector $p(C_{123})^2$ for all $371$ Lie--Racah rays and the explicit port-level rows of the alternating determinants. Independently, \texttt{verify\_\allowbreak bw\_\allowbreak racah\_\allowbreak fast.py} evaluates all $371$ squared rays on full-rank integer Weyl tensors. The exact rational weight vectors have SHA-256 prefixes \texttt{f61b0678}, \texttt{ebe0374d}, \texttt{575a121f}, \texttt{8253fc04}, \texttt{f0bbfa47} for $d=7,\dots,11$, and \texttt{b7fa4528} for the Young certificate in $d=11$. In dimension $8$ only $45$ rays are needed. The reason is that $N^3, \Phi^2, NY^2$ and every Lie--Casimir word depend only on the Lie bracket and the Killing form. They are therefore invariant under the full automorphism group $\Aut(\so(8))$, which includes triality. This reduces the $82$-dimensional $O(8)$-invariant space to $46$ dimensions, and the hyperplane of invariants vanishing at the balanced product to $45$ dimensions (cf.~Theorem~\ref{thm:D}(i)).
\end{remark}

\section{Proof of Theorem~\texorpdfstring{\ref{thm:A}}{A} and symmetric-space classification}\label{sec:thmA}

We first combine Propositions~\ref{prop:cross}, \ref{prop:ym-comm}, \ref{prop:elem-deriv}, and \ref{prop:cert} to show that a closed positive Einstein manifold satisfying \eqref{eq:thmA-pinch} is locally symmetric. Then we go through the compact symmetric spaces of dimensions $7$ through $11$ and compare each of them with the balanced threshold.

\subsection{Interpolation and reduction to \texorpdfstring{$\nabla W\equiv0$}{nabla W = 0}}

Let $d\in\{7,8,9,10,11\}$, and scale $(M^d,g)$ so that $\Ric=\lambda g$ with $\lambda=d-1$. We put $c_d:=3d-4$ and $\alpha_0:=c_d+4=3d$. Then $4<\alpha_0<\alpha_d^{\mathrm{Racah}}$, so we can write $\alpha_0=(1-\tau)\cdot 4 + \tau \alpha_d^{\mathrm{Racah}}$ with $\tau\in(0,1)$. By Proposition~\ref{prop:cross}(iv) we have $4K+H\ge0$, and by Proposition~\ref{prop:cert} we have $\alpha_d^{\mathrm{Racah}}K+H\ge0$. The convex combination of these two inequalities is
\begin{equation}\label{eq:interp}
 \alpha_0 K(W) + H(W) \ge 0 \qquad\text{for all } W\in W_d,
\end{equation}
without any assumption on the sign of $K(W)$.

We use \eqref{eq:interp} to compare $S(R)$ with the Simons integrand $2\Phi(W)-2\lambda N$. Let $t=\|W\|$, so that $N=t^2$, and at points with $t>0$ let $q=\Phi(W)/N$ and $y^2=Y^2(W)/N^2$. Dividing \eqref{eq:interp} by $N^2$, we obtain
\[
 \alpha_0(\theta_d^2 t^2 - q^2) + t^2(\lambda y^2 - 4\theta_d^2) \ge 0,
\]
and since $\alpha_0-4=c_d$ and $B_d=\lambda^2/\theta_d^2$, this is equivalent to
\[
 t^2 y^2 \ge \frac{\alpha_0}{\lambda}q^2 - c_d\lambda\frac{t^2}{B_d}.
\]
By Proposition~\ref{prop:cross}(iii) we have $S(R)/N = 4\lambda - 8q + t^2 y^2$. Notice that $4+2c_d=\alpha_0+c_d$ and $8+2c_d=2\alpha_0$. Inserting the above inequality and completing the square, we get
\begin{align}
 \frac{S(R) - c_d(2\Phi(W)-2\lambda N)}{N}
 &= (\alpha_0+c_d)\lambda - 2\alpha_0 q + t^2 y^2 \nonumber\\
 &\ge \frac{\alpha_0}{\lambda}(q-\lambda)^2 + c_d\lambda\Bigl(1 - \frac{t^2}{B_d}\Bigr). \label{eq:pointwise-square}
\end{align}
At points where $W=0$ the expression $S(R)-c_d(2\Phi(W)-2\lambda N)$ vanishes.

Now suppose that \eqref{eq:thmA-pinch} holds. Then $t^2\le B_d$ everywhere on $M$, and the right-hand side of \eqref{eq:pointwise-square} is nonnegative. We integrate over $M$ and use the Simons integral \eqref{eq:simons-int}, Proposition~\ref{prop:ym-comm}, and Proposition~\ref{prop:elem-deriv} to obtain
\[
 c_d\int_M \|\nabla W\|^2\,dV_g
 = c_d\int_M \bigl(2\Phi(W)-2\lambda N\bigr)dV_g
 \le \int_M S(R)dV_g
 \le C_0^{\mathrm{elem}}(d)\int_M \|\nabla W\|^2\,dV_g.
\]
Since $C_0^{\mathrm{elem}}(d)<c_d$ for every $d\in\{7,8,9,10,11\}$, it follows that $\nabla W\equiv0$ on $M$. Note that this includes the case in which equality $t^2=B_d$ is attained.

As $(M,g)$ is Einstein with $\Ric=(d-1)g$, the identity $\nabla W\equiv0$ gives $\nabla R\equiv0$, that is, $(M,g)$ is locally symmetric. By Myers' theorem its Riemannian universal cover $(\widetilde M,\tilde g)$ is compact. It is therefore a compact, simply connected, globally symmetric Einstein space with positive Einstein constant.

\subsection{Compact symmetric spaces in dimensions \texorpdfstring{$7$}{7} through \texorpdfstring{$11$}{11}}

By the de Rham decomposition theorem, $(\widetilde M,\tilde g)$ splits isometrically as a product of compact, simply connected, irreducible symmetric spaces with the same positive Einstein constant $\lambda=d-1$. The reducible case can be handled in every dimension.

\begin{prop}[Reducible case, all $d\ge4$]\label{prop:reducible}
Suppose $(\widetilde M^d,\tilde g)$ is a reducible compact simply connected Einstein manifold with $\Ric=\lambda\tilde g>0$. Then
\[
 \frac{\|W\|^2}{\lambda^2} \ge \frac{1}{\theta_d^2}
\]
pointwise on $\widetilde M$, with equality identically on $\widetilde M$ (equivalently, $\max_{\widetilde M}\|W\|^2/\lambda^2=1/\theta_d^2$) if and only if $(\widetilde M,\tilde g)$ is isometric, up to scaling, to the balanced round product $S^{\lfloor d/2\rfloor}\times S^{\lceil d/2\rceil}$.
\end{prop}

\begin{proof}
We group the de Rham factors into two nontrivial blocks of dimensions $k,l$ with $k+l=d$. Positivity of the Ricci curvature gives $k,l\ge2$. The curvature operator $R_k$ of a $k$-dimensional factor with Einstein constant $\lambda$ has scalar part $\frac{\lambda}{k-1}I_k$, of squared norm $\frac{\lambda^2 k}{2(k-1)}$, and Weyl part $W_k$. Mixed two-forms lie in the kernel of the curvature operator of the product, and therefore
\[
 \|R\|^2 = \frac{\lambda^2 k}{2(k-1)} + \frac{\lambda^2 l}{2(l-1)} + \|W_k\|^2 + \|W_l\|^2.
\]
Subtracting the scalar part $\frac{\lambda^2 d}{2(d-1)}$ of $R$, we obtain
\begin{align*}
 \frac{\|W\|^2}{\lambda^2}
 &= \frac{k}{2(k-1)} + \frac{l}{2(l-1)} - \frac{d}{2(d-1)} + \frac{\|W_k\|^2+\|W_l\|^2}{\lambda^2} \\
 &= \frac{d-2}{2(d-1)}\frac{kl}{kl-(d-1)} + \frac{\|W_k\|^2+\|W_l\|^2}{\lambda^2}.
\end{align*}
For fixed $d$ the function $s\mapsto s/(s-(d-1))$ is strictly decreasing on $(d-1,\infty)$. Hence the first term is minimal precisely when $kl$ is maximal, that is, for $\{k,l\}=\{\lfloor d/2\rfloor,\lceil d/2\rceil\}$, and its value is then $1/\theta_d^2$. In the case of equality we also have $W_k=0$ and $W_l=0$, so both blocks have constant positive sectional curvature. In particular, neither block splits further, since a product has vanishing mixed sectional curvatures. Thus $(\widetilde M,\tilde g)$ is isometric to $S^{\lfloor d/2\rfloor}\times S^{\lceil d/2\rceil}$.
\end{proof}

It remains to rule out the non-spherical irreducible symmetric spaces in dimensions $7\le d\le 11$.

\begin{prop}[Irreducible case, $7\le d\le 11$]\label{prop:irreducible}
Let $(\widetilde M^d,\tilde g)$ be a compact simply connected irreducible Riemannian symmetric space with $7\le d\le 11$ and $\Ric=\lambda\tilde g>0$. If $\widetilde M$ is not isometric to the round sphere $S^d$, then $\|W\|^2/\lambda^2 > 1/\theta_d^2$.
\end{prop}

\begin{proof}
Cartan's classification \cite[Ch.~X, Table~V]{helgason78} gives the following compact simply connected irreducible symmetric spaces of dimensions $7$ through $11$.
\begin{itemize}
\item Type~AI ($SU(r)/SO(r)$, dim $(r-1)(r+2)/2$): only $r=4$ ($d=9$), $SU(4)/SO(4)\simeq\Gr_3^+(\R^6)$.
\item Type~AII ($SU(2r)/Sp(r)$, dim $(r-1)(2r+1)$): none in $[7,11]$.
\item Type~AIII ($SU(p+q)/S(U(p)U(q))$, dim $2pq$): $\CP^4$ ($d=8$), $\CP^5$ ($d=10$), and $\Gr_2(\C^4)\simeq\Gr_2^+(\R^6)$ ($d=8$).
\item Type~BDI ($SO(p+q)/(SO(p)SO(q))$, dim $pq$): spheres ($p=1$), plus $(p,q)=(2,4)$ ($d=8$, $\Gr_2^+(\R^6)$), $(3,3)$ ($d=9$, $\Gr_3^+(\R^6)$), and $(2,5)$ ($d=10$, $\Gr_2^+(\R^7)$).
\item Type~CI ($Sp(r)/U(r)$, dim $r(r+1)$): none in $[7,11]$.
\item Type~CII ($Sp(p+q)/(Sp(p)Sp(q))$, dim $4pq$): $\HP^2$ ($d=8$).
\item Type~DIII ($SO(2r)/U(r)$, dim $r(r-1)$): none in $[7,11]$.
\item Type~II (compact simply connected simple Lie groups with bi-invariant metric): $SU(3)$ ($d=8$) and $Sp(2)=\operatorname{Spin}(5)$ ($d=10$); the smallest exceptional group $G_2$ has dimension $14$.
\item Exceptional quotients: $G_2/SO(4)$ ($d=8$); the next smallest is the Cayley plane $F_4/\operatorname{Spin}(9)$ ($d=16$).
\end{itemize}
In particular, the round sphere is the only compact irreducible symmetric space in dimensions $7$ and $11$.

For the non-projective spaces in dimensions $8,9,10$ a rank bound suffices. We normalize $\lambda=d-1$, so that $\tr R = m := d(d-1)/2$ and $\|W\|^2 = \|R\|^2 - m$. By the Ambrose--Singer theorem the image of $R\colon\Lambda^2\to\so(d)$ lies in the isotropy Lie algebra $\mathfrak{h}$, and hence $\operatorname{rank}(R)\le h:=\dim\mathfrak{h}$. The Cauchy--Schwarz inequality for the nonzero eigenvalues of $R$ gives
\begin{equation}\label{eq:rank-test}
 \frac{\|W\|^2}{\lambda^2} \ge \frac{m^2/h - m}{(d-1)^2}.
\end{equation}
The resulting lower bounds are listed in Table~\ref{tab:symm}. For every non-projective space they strictly exceed $1/\theta_d^2$.

Next consider $\CP^r$ ($d=2r$) with holomorphic sectional curvature $4$. Bourguignon and Karcher \cite{bk78} showed that $R=I+J^{\wedge 2}+2\omega\otimes\omega$ has eigenvalues $2$ (multiplicity $r^2-1$), $2r+2$ (multiplicity $1$), and $0$ (multiplicity $r(r-1)$), and that $\Ric=2(r+1)g$. Hence
\[
 \frac{\|W(\CP^r)\|^2}{\lambda^2} = \frac{3r(r-1)}{(r+1)(2r-1)},
\]
giving $36/35 > 16/21$ for $\CP^4$ ($d=8$) and $10/9 > 25/36$ for $\CP^5$ ($d=10$).

Finally, let $\HP^2$ ($d=8$) have quaternionic sectional curvature $4$. Its curvature operator is $R = I + \sum_{a=1}^3 J_a^{\wedge 2} + 2\sum_{a=1}^3\omega_a\otimes\omega_a = 4P_{\spalg(2)} + 8P_{\spalg(1)}$. It has eigenvalues $4$ on $\spalg(2)$ (multiplicity $10$), $8$ on $\spalg(1)$ (multiplicity $3$), and $0$ elsewhere, and $\Ric=16g$. Therefore
\[
 \frac{\|W(\HP^2)\|^2}{\lambda^2} = \frac{10\cdot 16 + 3\cdot 64}{16^2} - \frac{8}{2\cdot 7} = \frac{45}{56} = \frac{16}{21} + \frac{1}{24} > \frac{1}{\theta_8^2}.
\]
Thus every non-spherical irreducible compact symmetric space in $7\le d\le 11$ lies strictly above $1/\theta_d^2$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{All non-spherical compact simply connected irreducible symmetric spaces in $7\le d\le 11$, compared against the balanced product threshold $1/\theta_d^2$.}
\label{tab:symm}
\smallskip
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ccccc@{}}
\toprule
$d$ & $1/\theta_d^2$ & Irreducible space & $\dim\mathfrak{h}$ & Bound or exact $\|W\|^2/\lambda^2$ \\
\midrule
$7$  & $5/6$   & none & -- & -- \\
$8$  & $16/21$ & $SU(3)$ & $8$ & $\ge 10/7$ (rank bound) \\
$8$  & $16/21$ & $\Gr_2^+(\R^6)\simeq\Gr_2(\C^4)$ & $7$ & $\ge 12/7$ (rank bound) \\
$8$  & $16/21$ & $G_2/SO(4)$ & $6$ & $\ge 44/21$ (rank bound) \\
$8$  & $16/21$ & $\CP^4$ & $16$ & $= 36/35$ (exact) \\
$8$  & $16/21$ & $\HP^2$ & $13$ & $= 45/56 = 16/21 + 1/24$ (exact) \\
$9$  & $35/48$ & $SU(4)/SO(4)\simeq\Gr_3^+(\R^6)$ & $6$ & $\ge 45/16$ (rank bound) \\
$10$ & $25/36$ & $Sp(2)$ & $10$ & $\ge 35/18$ (rank bound) \\
$10$ & $25/36$ & $\Gr_2^+(\R^7)$ & $11$ & $\ge 170/99$ (rank bound) \\
$10$ & $25/36$ & $\CP^5$ & $25$ & $= 10/9$ (exact) \\
$11$ & $27/40$ & none & -- & -- \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Assume \eqref{eq:thmA-pinch}. By \eqref{eq:pointwise-square} and Propositions~\ref{prop:ym-comm}--\ref{prop:elem-deriv} we have $\nabla W\equiv0$, so the universal cover $(\widetilde M,\tilde g)$ is a compact simply connected symmetric Einstein space. By Propositions~\ref{prop:reducible} and \ref{prop:irreducible}, $(\widetilde M,\tilde g)$ is isometric up to scaling either to $S^d$ or to $S^{\lfloor d/2\rfloor}\times S^{\lceil d/2\rceil}$. If \eqref{eq:thmA-pinch} is strict everywhere, the balanced product is excluded, and $(M,g)$ has constant positive sectional curvature.
\end{proof}

\section{Weighted fifth-moment and normalized \texorpdfstring{$L^8$}{L8} pinching}\label{sec:moment}

In the proof of Theorem~\ref{thm:A}, the pointwise hypothesis $\|W\|^2\le B_d$ was used in only two places. It made $1-t^2/B_d$ nonnegative in \eqref{eq:pointwise-square}, and it bounded $\|W\|$ inside the derivative estimate \eqref{eq:elem-deriv}. Without a pointwise bound, these two effects have to be balanced against each other in an integral sense. We do this by testing the Simons equation with signed radial multipliers, and by using the sharper derivative bound of Proposition~\ref{prop:refined-deriv}. In this way we prove parts (i) and (ii) of Theorem~\ref{thm:B}. The only algebraic input is the Lie--Racah certificate of Proposition~\ref{prop:cert}.

As before we scale so that $\Ric=(d-1)g$ ($\lambda=d-1$). We write $N=\|W\|^2$, $X=N/B_d$, $u=\sqrt{X}=\|W\|/\sqrt{B_d}$, $F=\Phi(W)-\lambda N$, and $dm=dV_g/\Vol(M)$. Let $f$ be a locally Lipschitz radial multiplier. Near $\{W=0\}$ we replace $u$ with $\sqrt{X+\varepsilon}$ and let $\varepsilon\downarrow0$, using Kato's inequality $|\nabla\|W\||\le\|\nabla W\|$. With this understanding, testing \eqref{eq:simons-pde} against $f(u)W$ gives the weighted Simons identity
\begin{equation}\label{eq:weighted-simons}
 \int_M f(u)\|Z\|^2\,dm + B_d\int_M u f'(u)|\nabla u|^2\,dm = 2\int_M f(u)F\,dm.
\end{equation}
From Table~\ref{tab:certs} and interpolation of Proposition~\ref{prop:cert} with $4K+H\ge0$, we may use the rational parameters
\begin{equation}\label{eq:alpha-moment}
 (\alpha_7,\alpha_8,\alpha_9,\alpha_{10},\alpha_{11}) = \Bigl(\frac{108}{5},\,\frac{259}{10},\,\frac{277}{10},\,\frac{169}{5},\,44\Bigr),
 \qquad C_d := \alpha_d - 4.
\end{equation}
For each $d$, the computation leading to \eqref{eq:pointwise-square}, carried out with $\alpha_d, C_d$, gives the global pointwise bound
\begin{equation}\label{eq:global-S-lower}
 S(R) \ge 2C_d F + \frac{\alpha_d}{\lambda}\frac{F^2}{N} + C_d\lambda N(1-X),
\end{equation}
with $F^2/N$ extended continuously by $0$ where $N=0$.

\begin{proof}[Proof of Theorem~\ref{thm:B}(i)]
The idea is to test the Simons identity with a multiplier that is negative where $\|W\|$ is small and positive where it is large. For $k\in[1,2]$ let $g(X)=X^{k/2}-1$. By concavity of $s\mapsto s^{1/k}$ we have $\sqrt{X}\le 1+g(X)/k$ for all $X\ge0$, so Proposition~\ref{prop:refined-deriv} yields
\[
 \int_M S(R)\,dm \le \int_M \bigl(T_d(1+g/k)-2\bigr)\|Z\|^2\,dm.
\]
By \eqref{eq:simons-int} and \eqref{eq:weighted-simons} with $f=g$, we may replace $\int g\|Z\|^2$ by $2\int g F - \frac12\int g'(N)|\nabla N|^2$. We combine this with \eqref{eq:global-S-lower}, set $m_d:=C_d+2-T_d$ and $\eta_d:=T_d^2/(\alpha_d C_d)$, and complete the square in $F$. This gives
\begin{align*}
 C_d\lambda\int_M N\Bigl(X-1+\frac{\eta_d}{k^2}g^2\Bigr)\,dm
 &\ge m_d\int_M \|Z\|^2\,dm + \frac{T_d}{2k}\int_M g'(N)|\nabla N|^2\,dm \\
 &\quad + \frac{\alpha_d}{\lambda}\int_M \frac{\bigl(F-\frac{\lambda T_d}{k\alpha_d}Ng\bigr)^2}{N}\,dm.
\end{align*}
It remains to trade $X-1$ on the left for $X^k-1$. By the weighted AM--GM inequality, $(2-k)X^k+2(k-1)X^{k/2}\ge kX$, which can be rewritten as $X^k-1-k(X-1)\ge (k-1)(X^{k/2}-1)^2$. Thus
\begin{align}
 \int_M N(X^k-1)\,dm
 &\ge \frac{k m_d}{C_d\lambda}\int_M \|Z\|^2\,dm
  + \frac{T_d}{2C_d\lambda}\int_M g'(N)|\nabla N|^2\,dm \nonumber\\
 &\quad + \frac{k\alpha_d}{C_d\lambda^2}\int_M \frac{\bigl(F-\frac{\lambda T_d}{k\alpha_d}Ng\bigr)^2}{N}\,dm
  + \Bigl(k-1-\frac{\eta_d}{k}\Bigr)\int_M N g^2\,dm. \label{eq:moment-defect}
\end{align}
With \eqref{eq:alpha-moment} and Proposition~\ref{prop:refined-deriv}, exact rational arithmetic shows that $m_d>0$ and $\eta_d<3/4$ for all $d\in\{7,8,9,10,11\}$ (see \texttt{bw\_weighted\_moment.py}). For $k=3/2$ we therefore have $k-1-\eta_d/k>0$, so every term on the right-hand side of \eqref{eq:moment-defect} is nonnegative. Hence $\int_M N(X^{3/2}-1)\,dm\ge0$, which is $\int_M\|W\|^5\,dm\ge B_d^{3/2}\int_M\|W\|^2\,dm$. In the case of equality we get $\|Z\|\equiv0$ and $Ng^2\equiv0$. So either $W\equiv0$, or $N\equiv B_d$ with $\nabla W\equiv0$; in the latter case Propositions~\ref{prop:reducible}--\ref{prop:irreducible} identify the universal cover as $S^p\times S^q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}(ii)]
This time the multiplier is linear in $u$. We write $x=\Phi(W)/(\lambda N)$, extended continuously by $0$ at $N=0$. In this notation \eqref{eq:global-S-lower} reads
\[
 \frac{S(R)}{\lambda N} \ge C_d(x^2-u^2) + 4(x-1)^2.
\]
We take $f(u)=1+t(u-1)$ with $t:=\sqrt{\alpha_d/C_d}>1$. The aim is to bound $2f(u)F$ by $S(R)/C_d$ plus a term that depends on $u$ alone. To this end we write $2f(x-1)=x^2-u^2-(x-f)^2+u^2+f^2-2f$. The Cauchy--Schwarz inequality for the two squares gives
\[
 (x-f)^2 + \frac{4}{C_d}(x-1)^2 \ge \frac{4}{\alpha_d}(f-1)^2 = \frac{4}{C_d}(u-1)^2,
\]
while $u^2+f^2-2f-\frac{4}{C_d}(u-1)^2 = u^2 + (1+t(u-1))^2 - 2(1+t(u-1)) - (t^2-1)(u-1)^2 = 2u(u-1)$ identically. Consequently,
\[
 2\lambda B_d u^3(u-1) \ge 2f(u)F - \frac{S(R)}{C_d}
\]
pointwise on $M$, with both sides extended continuously by $0$ at $u=0$. We divide by $B_d$, integrate over $(M,dm)$, and substitute \eqref{eq:weighted-simons} and Proposition~\ref{prop:refined-deriv}, which gives $\int S\le \int(T_d u-2)\|Z\|^2$. The result is
\begin{equation}\label{eq:L8-core}
 2\lambda\int_M u^3(u-1)\,dm
 \ge \int_M \Bigl[\Bigl(1-t+\frac{2}{C_d}\Bigr) + \Bigl(t-\frac{T_d}{C_d}\Bigr)u\Bigr]\frac{\|Z\|^2}{B_d}\,dm
 + t\int_M u|\nabla u|^2\,dm.
\end{equation}

So far the hypothesis of (ii) has not been used. Assume now that $\|u\|_{L^8(dm)}\le 1$. Then H\"older's inequality gives
\[
 \int_M u^4\,dm \le \|u\|_{L^8(dm)}\,\|u^{3/2}\|_{L^{16/7}(dm)}^2 \le \|u^{3/2}\|_{L^{16/7}(dm)}^2.
\]
To bound the left-hand side of \eqref{eq:L8-core} from above, we use a Sobolev inequality. On the unit round sphere $S^d$, the sharp subcritical interpolation inequality of Beckner \cite{beckner93} and Dolbeault--Esteban--Loss \cite[Eq.~(1.1)]{del17} states that $\|v\|_s^2 \le \|v\|_2^2 + \frac{s-2}{d}\|\nabla v\|_2^2$ for every $2\le s\le \frac{2d}{d-2}$. By Ilias \cite{ilias83}, who uses L\'evy--Gromov isoperimetric rearrangement, the same inequality holds on any closed manifold with $\Ric\ge(d-1)g$ and normalized volume $dm$. Since $s=\frac{16}{7}<\frac{2d}{d-2}$ for all $7\le d\le 11$, we may apply it to $v=u^{3/2}$, for which $|\nabla v|^2=\frac94 u|\nabla u|^2$. This gives
\[
 2\lambda\int_M u^3(u-1)\,dm
 \le 2\lambda\bigl(\|u^{3/2}\|_{16/7}^2 - \|u^{3/2}\|_2^2\bigr)
 \le \frac{9\lambda}{7d}\int_M u|\nabla u|^2\,dm.
\]
We combine this upper bound with \eqref{eq:L8-core} and Kato's inequality $|\nabla u|^2\le\|Z\|^2/B_d$. It remains to check the signs of three coefficients. With \eqref{eq:alpha-moment} and Proposition~\ref{prop:refined-deriv}, exact rational arithmetic (\texttt{bw\_weighted\_moment.py}) shows that for all $d\in\{7,8,9,10,11\}$
\[
 1-t+\frac{2}{C_d} > 0, \qquad t-\frac{T_d}{C_d} > 0, \qquad 2t - \frac{T_d}{C_d} > \frac{9\lambda}{7d}.
\]
Thus every coefficient on the right-hand side of \eqref{eq:L8-core} stays strictly positive after we absorb $\frac{9\lambda}{7d}\int u|\nabla u|^2$. It follows that $Z=\nabla W\equiv0$. Hence $u$ is constant with $u\le 1$, and Propositions~\ref{prop:reducible}--\ref{prop:irreducible} complete the proof.
\end{proof}

\section{Sharp critical \texorpdfstring{$L^{11/2}$}{L11/2} pinching in dimension eleven}\label{sec:crit11}

We now prove Theorem~\ref{thm:B}(iii). In dimension $11$ the critical Sobolev exponent is $2d/(d-2)=22/9$. With the radial test function $h=\sqrt{2a}\,u^{3/2}$, the Sobolev inequality produces a gradient term proportional to $1+e$, where $e=\frac{18\lambda}{d(d-2)}-1=\frac{9}{11}<1$. The excess $e$ has to be absorbed by the curvature term. If we estimated the radial and angular parts of $\nabla W$ separately and then used Kato's inequality, we would lose too much. Instead, we keep the radial direction $X=\xi\otimes U$ coupled to the curvature--gradient operator $A_U=B_{\sqrt{B_{11}}U}$, by means of a rank-one resolvent estimate. The input for this estimate is Ge's real skew-symmetric DDVV inequality. The argument needs $e<1$; see Remark~\ref{rem:d10-obs}.

\subsection{A fibrewise quartic bound from the skew-symmetric DDVV inequality}

The first step is a uniform bound for the quartic part $Y^2$ of the semisymmetry defect on unit operators. In the proof of Lemma~\ref{lem:resolvent} it controls how far $A_U$ can move the radial direction.

\begin{lemma}\label{lem:ddvv}
For every $d\ge4$ and every symmetric endomorphism $U$ of $\so(d)$ with Hilbert--Schmidt norm $\|U\|=1$,
\[
 Y^2(U) := \sum_{a=1}^m \|\rho(UE_a)U\|^2 \le 4.
\]
\end{lemma}

\begin{proof}
Let $(E_i)_{i=1}^m$ be an orthonormal basis of $\so(d)$ diagonalizing $U$, with eigenvalues $t_i$ ($\sum t_i^2=1$). We put $c_{ijk}=\ip{[E_i,E_j]}{E_k}$, $b_{ij}=\|[E_i,E_j]\|^2=\sum_k c_{ijk}^2$, $D=\sum_{i,j}t_i^2t_j^2 b_{ij}$, and $G=\sum_{i,j,k}c_{ijk}^2 t_i^2 t_j t_k$. Expanding $Y^2(U)=\sum_{i,j,k}c_{ijk}^2 t_i^2(t_j-t_k)^2$, we get $Y^2(U)=2D-2G$. On the other hand, $c_{ijk}^2$ is totally symmetric, so
\[
 3D + 6G = \sum_{i,j,k} c_{ijk}^2 (t_i t_j + t_j t_k + t_k t_i)^2 \ge 0,
\]
so $Y^2(U)\le 3D$. It therefore suffices to show $D\le 4/3$.

This is precisely the real skew-symmetric DDVV inequality of Ge \cite[Theorem~1.1(ii)]{ge14}. With the Frobenius normalization $\|A\|_F^2=2\|A\|^2$ used there the constant is $2/3$, which becomes $4/3$ here. For completeness we give a short proof. Let $E_i\in\so(d)$ be a unit vector, brought into canonical $2\times 2$ block form with rotation speeds $s_1,\dots,s_r\ge0$, $\sum s_\alpha^2=1$. The nonzero eigenvalues of $-\ad_{E_i}^2$ are $s_\alpha^2$, from pairing a block with the kernel, and $(s_\alpha\pm s_\beta)^2$, each with multiplicity $2$ for $\alpha<\beta$. So the only eigenvalues strictly exceeding $1$ are those $(s_\alpha+s_\beta)^2>1$, each counted twice. Two disjoint pairs $\{\alpha,\beta\}$ and $\{\gamma,\delta\}$ with $s_\alpha+s_\beta>1$ and $s_\gamma+s_\delta>1$ would satisfy $s_\alpha^2+s_\beta^2+s_\gamma^2+s_\delta^2 > \frac12+\frac12=1$, which is impossible. Hence the pairs with $s_\alpha+s_\beta>1$ form a star or a triangle. For a triangle on three speeds, $\sum_{\alpha<\beta}((s_\alpha+s_\beta)^2-1)\le 4\sum s_\alpha^2-3\le 1$. For a star with center $x$ and $k$ leaves whose squares sum to $1-x^2$, the Cauchy--Schwarz inequality gives
\begin{align*}
 \sum_{\beta=1}^k \bigl((x+s_\beta)^2-1\bigr)
 &\le k x^2 + (1-x^2) + 2x\sqrt{k(1-x^2)} - k \\
 &\le 1-x^2 + 2x\sqrt{k(1-x^2)} - k(1-x^2) \le 1,
\end{align*}
since $(x-\sqrt{k(1-x^2)})^2\ge0$ implies $2x\sqrt{k(1-x^2)}\le k(1-x^2)+x^2$. Counting the multiplicity $2$, we find that the trace of $(-\ad_{E_i}^2-I)_+$ is at most $2$. Hence $\sum_j(b_{ij}-1)_+\le 2$ for every $i$, while $b_{ii}=0$ and $(b_{ij}-1)_+\le 1$. With $z=\sum_i t_i^4$, we bound $D=\sum_{i\neq j}t_i^2t_j^2 + \sum_{i\neq j}t_i^2t_j^2(b_{ij}-1)_+$ in two ways:
\begin{align*}
 D &\le (1-z) + \sum_{i\neq j} t_i^2 t_j^2 = 2(1-z), \\
 D &\le (1-z) + \frac12\sum_{i\neq j}(t_i^4+t_j^4)(b_{ij}-1)_+ \le (1-z) + 2z = 1+z.
\end{align*}
Hence $D\le \min(2-2z, 1+z)\le 4/3$, and therefore $Y^2(U)\le 3D\le 4$.
\end{proof}

\subsection{Marked rank-one resolvent and proof of Theorem~\texorpdfstring{\ref{thm:B}(iii)}{B(iii)}}

From now on $d=11$, so that $\lambda=10$, $\theta_{11}^2=40/27$, and $B:=B_{11}=135/2$. By the harmonic-Young part of Proposition~\ref{prop:cert}, verified offline by \texttt{check\_critical\_11.py}, we have $\alpha_{11}^{\mathrm{Young}}K+H\ge0$ with $\alpha_{11}^{\mathrm{Young}}\approx 59.572814>58$. Thus $C:=\alpha_{11}^{\mathrm{Young}}-4>54$, and we let $a=54$ and $e=\frac{18\lambda}{d(d-2)}-1=\frac{9}{11}$. The next lemma is the rank-one estimate announced at the beginning of the section. It says that $aI-A_U$ dominates $ea$ times the radial part of $Z$, with a margin proportional to $\|Z\|^2$.

\begin{lemma}[Marked rank-one resolvent]\label{lem:resolvent}
For every unit $U\in W_{11}$ and every $Z\in\R^{11}\otimes W_{11}$, let $A_U:=B_{\sqrt{B}\,U}$ on $\R^{11}\otimes W_{11}$. Then
\[
 \ip{(aI - A_U)Z}{Z} \ge e a \sum_{i=1}^{11}\ip{Z_i}{U}^2 + \frac{3}{11}\|Z\|^2.
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:elem-deriv}, for every $Z\in\R^{11}\otimes W_{11}$ we have
\[
 |\ip{A_U Z}{Z}| \le 4\sqrt{\frac{d-1}{d+1}B}\,\|Z\|^2 = 4\sqrt{\frac{10}{12}\cdot\frac{135}{2}}\,\|Z\|^2 = 30\|Z\|^2,
\]
so $\|A_U\|_{\mathrm{op}}\le 30 < 54 = a$ and $aI-A_U\ge 24I$ is strictly positive definite.

Now let $\xi\in\R^{11}$ be a unit vector and $X=\xi\otimes U$, so that $\|X\|=1$. In an orthonormal frame with $e_1=\xi$ we have $\ip{X}{A_U X}=-\sqrt{B}\,\ip{U}{\rho(U(\xi\wedge\xi))U}=0$, while
\[
 \|A_U X\|^2 = B\sum_{j=2}^{11} \|\rho(U(\xi\wedge e_j))U\|^2
 \le B\sum_{c=1}^{55} \|\rho(U E_c)U\|^2 = B Y^2(U) \le 4B = 270,
\]
because $\{\xi\wedge e_j: 2\le j\le 11\}$ is an orthonormal set in $\Lambda^2\R^{11}$, and by Lemma~\ref{lem:ddvv}. We evaluate the resolvent identity $(aI-A_U)^{-1} = \frac1a I + \frac{1}{a^2}A_U + \frac{1}{a^2}A_U(aI-A_U)^{-1}A_U$ on $X$. The middle term drops out because $A_U X\perp X$, and we obtain
\[
 e a \ip{X}{(aI-A_U)^{-1}X}
 \le e\Bigl(1 + \frac{\|A_U X\|^2}{a(a-\|A_U\|_{\mathrm{op}})}\Bigr)
 \le \frac{9}{11}\Bigl(1 + \frac{270}{54\cdot 24}\Bigr)
 = \frac{9}{11}\cdot\frac{29}{24}
 = \frac{87}{88} < 1.
\]
Hence the self-adjoint operator $P_X:=X\otimes X$ satisfies $aI-A_U-ea P_X \ge \frac{1}{88}(aI-A_U)\ge \frac{24}{88}I = \frac{3}{11}I$. Given a nonzero $Z$, we choose $\xi$ along the vector $(\ip{Z_i}{U})_{i=1}^{11}$. Then $\ip{X}{Z}^2=\sum_{i=1}^{11}\ip{Z_i}{U}^2$, and the lemma follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}(iii)]
As in Section~\ref{sec:moment}, we write $u=\|W\|/\sqrt{B}$, $x=\Phi(W)/(\lambda N)$, and $F=\Phi(W)-\lambda N$. The universal bound $S/(B\lambda u^2)\ge 4(x-1)^2$ follows from $4K+H\ge0$. Combined with \eqref{eq:global-S-lower}, it yields
\[
 \frac{S(R)}{B\lambda u^2} \ge 4(x-1)^2 + C(x^2-u^2)_+.
\]
We use the multiplier $f(u)=a u$ and the test function $h(u)=\sqrt{2a}\,u^{3/2}$, where $a=54<C$. At every point with $u>0$ we then have
\[
 \frac{(u-1)h^2 - (2fF - S)/(B\lambda)}{u^2}
 \ge 4(x-1)^2 + 2a u(u-x) + C(x^2-u^2)_+ \ge 0:
\]
for $x\le u$ every term is nonnegative, while for $x>u$ we have $C(x+u)>2au$. Both sides extend continuously to $0$ at $u=0$.

We integrate over $(M,dm)$ and apply the weighted Simons identity \eqref{eq:weighted-simons} together with Proposition~\ref{prop:ym-comm}. No regularization is needed here, since $f(u)W=a|W|W/\sqrt{B}\in C^{1,1}$ and $h\in C^{1,1/2}$ have no singularity on $\{W=0\}$. We obtain
\begin{equation}\label{eq:crit11-int}
 \lambda\int_M (u-1)h^2\,dm
 \ge \int_M \Bigl(2\|Z\|^2 + u\ip{(aI-A_U)Z}{Z}\Bigr)\frac{dm}{B} + a\int_M u|\nabla u|^2\,dm,
\end{equation}
where $U=W/\|W\|$ wherever $W\neq0$.

The left-hand side of \eqref{eq:crit11-int} is bounded from above by the Sobolev inequality at the critical exponent. Since $(M,g)$ is closed and Einstein with $\Ric=\lambda g=10g$, the results of Aubin \cite{aubin76} and Obata \cite{obata71} imply that $g$ minimizes the Yamabe functional in its conformal class $[g]$. Thus $Y(M,[g])=d(d-1)\Vol(M)^{2/d}$, and in terms of the normalized measure $dm$ the Yamabe inequality becomes the sharp critical Sobolev inequality
\begin{equation}\label{eq:obata-sobolev}
 \|h\|_{L^{\frac{2d}{d-2}}(dm)}^2 - \|h\|_{L^2(dm)}^2
 \le \frac{4}{d(d-2)}\int_M |\nabla h|^2\,dm.
\end{equation}
Now we use the hypothesis $\|u\|_{L^{d/2}(dm)}\le 1$. We multiply by $\lambda$, apply H\"older's inequality, and substitute $|\nabla h|^2 = \frac92 a u|\nabla u|^2$. This gives
\begin{align*}
 \lambda\int_M (u-1)h^2\,dm
 &\le \lambda\bigl(\|u\|_{d/2}\|h\|_{\frac{2d}{d-2}}^2 - \|h\|_2^2\bigr) \\
 &\le \frac{4\lambda}{d(d-2)}\int_M |\nabla h|^2\,dm
 = (1+e)a\int_M u|\nabla u|^2\,dm.
\end{align*}
We compare this with \eqref{eq:crit11-int}. The excess gradient term is purely radial, because $|\nabla u|^2 = B^{-1}\sum_i\ip{Z_i}{U}^2$ a.e.~on $\{W\neq0\}$. Therefore
\[
 \int_M \Bigl[2\|Z\|^2 + u\Bigl(\ip{(aI-A_U)Z}{Z} - ea\sum_{i=1}^{11}\ip{Z_i}{U}^2\Bigr)\Bigr]\frac{dm}{B} \le 0.
\]
By Lemma~\ref{lem:resolvent} the integrand is at least $(2+\frac{3}{11}u)\|Z\|^2/B$, and so $Z=\nabla W\equiv0$. Hence $u$ is constant with $u\le 1$, and Propositions~\ref{prop:reducible}--\ref{prop:irreducible} identify the universal cover as $S^{11}$ or $S^5\times S^6$. The conformal Yamabe--Weyl form follows from Obata's identity $Y(M,[g])=11\lambda\Vol(M)^{2/11}$ and the conformal invariance of $\|W_g\|_{L^{11/2}(dV_g)}$.
\end{proof}

\begin{remark}[Boundary at dimension $10$ and radial obstructions in $d=7$--$9$]\label{rem:d10-obs}
The marked resolvent proof above works in any Einstein dimension with $0<e=\frac{18(d-1)}{d(d-2)}-1<1$ provided the mixed certificate supports $a>2\sqrt{B}(1+1/\sqrt{1-e})$. At $d=10$, $e=41/40>1$ already violates $e<1$, and moreover \texttt{check\_critical\_10\_obstacle.py} exhibits an explicit rational Einstein Cartan jet on the $(1,3,6)$ splitting for which the unchanged $f=au, h^2=2au^3$ test requires $a^2\ge 683046984375/756910144 > 900$, exceeding both current $d=10$ certificates ($C<30$). Similarly, in $d=7,8,9$, explicit rational Cartan jets rule out any fixed-coefficient commutator combined with radial scalar critical Sobolev tests (\texttt{bw\_joint\_critical.py}). These are obstructions to a specific radial proof architecture, not counterexamples to the conjectural critical $L^{d/2}$ inequality in $7\le d\le 10$.
\end{remark}

\section{Fixed-dimension isolation of the balanced threshold}\label{sec:isolation}

In this section we prove Theorem~\ref{thm:C} along the lines sketched in the introduction. The argument is by contradiction. Let $d\in\{7,8,9,10,11\}$, and suppose that there is a sequence $(M_k,g_k)$ of closed connected Einstein $d$-manifolds with $\Ric=\lambda g_k$ ($\lambda=d-1$), none of whose universal covers is isometric to $S^d$ or $S^p\times S^q$, such that $\sup_{M_k} \|W_k\|^2 \to B_d$.

\subsection{Upgrade to \texorpdfstring{$C^\infty$}{C-infinity} curvature-jet convergence}

We first show that the curvature of $(M_k,g_k)$ becomes parallel in every $C^j$ norm. By \eqref{eq:pointwise-square} and Propositions~\ref{prop:ym-comm}--\ref{prop:elem-deriv}, the strict margin $c_d-C_0^{\mathrm{elem}}(d)>0$ gives the normalized energy decay $\int_{M_k}\|\nabla W_k\|^2\,dm_k\to0$. The curvature tensors $R_k$ are uniformly bounded on $M_k$, because $\|W_k\|$ is. Under the unnormalized Ricci flow each Einstein metric evolves homothetically, $g_k(t)=(1-2\lambda t)g_k$, and these flows exist on a uniform time interval. Shi's derivative estimates \cite{shi89} therefore give uniform bounds $\|\nabla^j R_k\|_\infty\le M_j(d)$ for every $j\ge1$.

In particular, $\|\nabla W_k\|$ is uniformly Lipschitz. This is where collapsing could cause trouble, since an $L^2$ bound controls a Lipschitz function only on balls of definite volume. Here, however, volumes are measured relative to the whole manifold. By Myers' theorem ($\operatorname{diam}(M_k)\le\pi$) and the Bishop--Gromov relative volume comparison theorem, any ball of radius $r\in(0,\pi)$ in $(M_k,g_k)$ carries normalized volume at least $\kappa_d r^d$. No lower bound on $\Vol(M_k)$ or on the injectivity radius is needed. Consequently, $\int_{M_k}\|\nabla W_k\|^2\,dm_k\to0$ implies $\|\nabla W_k\|_\infty\to0$, and interpolation with the uniform Shi bounds gives $\|\nabla^j R_k\|_\infty\to0$ for all $j\ge1$. The diameters are bounded, so the oscillation of $\|W_k\|^2$ tends to zero. By Theorem~\ref{thm:A} we have $\sup\|W_k\|^2>B_d$, and hence $\|W_k\|^2\to B_d$ uniformly. Moreover, $S(R_k)\to0$ uniformly by the Ricci commutator identity.

Next we identify the limit of the curvature operators. In each tangent space, an algebraic Einstein curvature tensor $R=I+W$ with $\|W\|^2=B_d$ and $S(R)=0$ is algebraically symmetric. By Propositions~\ref{prop:reducible}--\ref{prop:irreducible} it therefore lies in the compact $O(d)$-orbit $\mathcal{O}_d$ of the balanced product curvature operator $R_0=I+P_0$. For large $k$, nearest-point projection onto the smooth compact submanifold $\mathcal{O}_d$ defines a smooth model curvature field $R_{0,k}=I+P_k$ with $\|R_k-R_{0,k}\|_{C^j}\to0$ for every $j\ge0$. The model field determines a splitting $TM_k=E_k\oplus F_k$ of ranks $p,q$; when $p=q$, we may have to pass to the orientation-preserving double cover in order to order the two eigen-distributions. The splitting defines smooth orthogonal projections $\Pi_k$ and $I-\Pi_k$, whose covariant derivatives of all orders $j\ge1$ tend uniformly to zero.

\subsection{Product-orbit Hessian coercivity and differential Bianchi control}\label{subsec:coercivity}

We now linearize the Simons equation at the model field. From here on we drop the subscript $k$ and write $V=W-P=fP+H$, where $f=\ip{V}{P}/B_d$ is the radial mode and $H$ is orthogonal both to $P$ and to the tangent space $T_P\mathcal{O}_d$. The next lemma shows that the linearized operator is coercive on the component $H$, and that the derivative of the model field is controlled by that of $V$.

\begin{lemma}[Product-orbit coercivity and Bianchi control]\label{lem:coercivity}
Let $L_0=2\lambda\id - 2DQ_P$ on $W_d$ be the algebraic linearization of \eqref{eq:simons-pde} at the balanced model $P$.
\begin{enumerate}
\item[(i)] $L_0(P)=-2\lambda P$, $L_0$ vanishes on $T_P\mathcal{O}_d$, and $L_0\ge\lambda\gamma_d\id$ on $(T_P\mathcal{O}_d\oplus\R P)^\perp$, where $\gamma_d=\min\{\frac{2}{q-1},\,2-\frac{2}{p-1}-\frac{2}{q-1}\}>0$ for all $d\ge7$.
\item[(ii)] Pointwise on $M$, $|\nabla P|\le C_d|\nabla V|$ for a constant $C_d$ depending only on $d$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), let $R_0=I+P$ have eigenvalues $a=\lambda/(p-1)$ on $\Lambda^2 E$, $b=\lambda/(q-1)$ on $\Lambda^2 F$, and $0$ on $E\otimes F$. Polarizing Hamilton's quadratic map gives $DQ_{R_0}(X)=2\lambda X-\frac12 C_{R_0}X$, where $C_{R_0}=\frac{\lambda}{p-1}C_{\so(p)}+\frac{\lambda}{q-1}C_{\so(q)}$ is the product-weighted Casimir operator. Since $DQ_I|_{W_d}=0$, we obtain $L_0=C_{R_0}-2\lambda\id$. It remains to list the eigenvalues of $C_{R_0}/\lambda$ on the summands of $W_d$ under $O(p)\times O(q)$. They are $0$ on the scalar line $\R P$, $2$ on the orbit tangent $E\otimes F$, and $4$ on the factor Weyl tensors $W_p\oplus W_q$ and on the mixed trace-free hooks. On the trace-free symmetric squares $S_0^2E, S_0^2F$ of the factors they are $\frac{2p}{p-1},\frac{2q}{q-1}$, on $S_0^2E\otimes S_0^2F$ the eigenvalue is $\frac{2p}{p-1}+\frac{2q}{q-1}$, and on $\Lambda^2E\otimes\Lambda^2F$ it is $4-\frac{2}{p-1}-\frac{2}{q-1}$. Subtracting $2$, we obtain the strict gap $\gamma_d>0$, explicitly $1/3, 2/3, 1/2, 1/2, 2/5$ for $d=7,\dots,11$.

For (ii), the second Bianchi identity on $R=I+P+V$ reads $\operatorname{Alt}\nabla P = -\operatorname{Alt}\nabla V$. We evaluate the mixed $E\wedge F$ component of $\operatorname{Alt}\nabla P$ on $X,Y\in E$ and $Z\in F$. The other two cyclic permutations have no mixed component, so the result is $a\bigl((\nabla_Z\Pi)X\wedge Y + X\wedge(\nabla_Z\Pi)Y\bigr)$. For $p\ge2$ the linear map $A\mapsto (AX\wedge Y+X\wedge AY)$ on $\Hom(E,F)$ is injective. With the roles of $E,F$ reversed, the same argument controls the rest of $\nabla\Pi$, and hence $|\nabla P|\le C_d|\nabla V|$.
\end{proof}

The Simons equation \eqref{eq:simons-pde} becomes $\nabla^*\nabla W + L_0 V = 2Q(V)$, and we test it against $V$. Since $V\perp T_P\mathcal{O}_d$, the cross term is controlled by the second fundamental form $II_{\mathcal{O}_d}$ of the compact orbit $\mathcal{O}_d$: we have $|\ip{\nabla P}{\nabla V}|=|\sum_i\ip{V}{II_{\mathcal{O}_d}(\nabla_i P,\nabla_i P)}|\le C\|V\|_\infty|\nabla P|^2$. By Lemma~\ref{lem:coercivity}, the quadratic terms can be absorbed as $\|V\|_\infty\to0$, and we obtain
\begin{equation}\label{eq:VH-by-f}
 \|\nabla V\|_2 + \|H\|_2 + \|\nabla P\|_2 \le C'_d \|f\|_2.
\end{equation}
If $f\equiv0$ along a subsequence, then $V\equiv0$ and $\nabla P\equiv0$, which contradicts the choice of $M_k$. Otherwise we test \eqref{eq:simons-pde} against $h P$ for arbitrary $h\in C^\infty(M)$. Since $\|P\|^2\equiv B_d$ and $H\perp P$, we have $\ip{\nabla W}{P}=\ip{\nabla(fP+H)+ \nabla P}{P}=B_d\,df$, and we obtain, in the weak sense,
\[
 B_d(-\Delta - 2\lambda)f = 2\ip{Q(V)}{P} - \ip{\nabla W}{\nabla P}.
\]
By \eqref{eq:VH-by-f} and $\|V\|_\infty+\|\nabla W\|_\infty\to0$, the right-hand side has $L^2$-norm $o(\|f\|_2)$. In other words, $f$ is an approximate eigenfunction of $-\Delta$ with eigenvalue $2\lambda$. By the spectral theorem for the self-adjoint Laplacian $L=-\Delta$ on the closed manifold $M_k$, there is a sequence of eigenvalues $t_k\in\Spec(-\Delta_{g_k})$ converging to $2\lambda$.

\subsection{Intrinsic spectral exclusion of \texorpdfstring{$2\lambda$}{2 lambda} and proof of Theorem~\texorpdfstring{\ref{thm:C}}{C}}

It remains to show that this cannot happen. On the exact product $S^p\times S^q$ the value $2\lambda$ is not an eigenvalue; we need a version of this fact that survives small perturbations and uses no bound on the injectivity radius. Only the almost-product structure of $(M_k,g_k)$ enters, so we state the result in that generality.

\begin{prop}[Spectral exclusion near $2\lambda$]\label{prop:spec-excl}
Along any sequence $(M_k,g_k)$ of closed manifolds admitting smooth orthogonal splittings $TM_k=E_k\oplus F_k$ of ranks $p,q\ge3$ with $\|R_k-R_{0,k}\|_{C^6}+\|\nabla\Pi_k\|_{C^5}\to0$, no eigenvalue of $-\Delta_{g_k}$ can converge to $2\lambda$.
\end{prop}

\begin{proof}
Suppose that $Lu_k=t_k u_k$ with $\|u_k\|_2=1$ and $t_k\to2\lambda$. We first note that $\|\nabla^h u_k\|_2\le C_h$ uniformly for every $h\le 6$. This follows by induction, commuting derivatives in $\nabla^*\nabla(\nabla^h u_k)=t_k\nabla^h u_k+\sum\nabla^a R*\nabla^{h-a}u_k$ and integrating by parts. Only the uniform $C^6$ curvature bounds are used here, and no Sobolev inequality or volume lower bound.

The idea is to split $L$ into the Laplacians of the two factors, and to compare each of them with its round model, where certain polynomials in the Laplacian are squares of natural differential operators. Let $A=-\divg(\Pi\grad)$ and $B'=-\divg((I-\Pi)\grad)$ be the formally self-adjoint partial Laplacians, so that $L=A+B'$. On an exact round $p$-sphere of sectional curvature $k_p=\lambda/(p-1)$, the fully symmetric trace-free covariant derivative operators $D_m$ ($m=2,3$) satisfy
\[
 D_2^* D_2 = c_2 P_{2,p}(L),\qquad D_3^* D_3 = c_3 P_{3,p}(L),
\]
where $c_2,c_3>0$, $P_{2,p}(x)=x(x-a_p)$, $P_{3,p}(x)=P_{2,p}(x)(x-b_p)$, $a_p=p k_p=\frac{p\lambda}{p-1}$, and $b_p=2(p+1)k_p=\frac{2(p+1)\lambda}{p-1}>2\lambda$. This holds because every $O(p+1)$-invariant scalar differential operator is a polynomial in $L$ with positive leading symbol, and $D_m$ annihilates spherical harmonics of degree $<m$. On the exact product $S^p\times S^q$, the factor operators $D_{2,A},D_{3,A}$ and the mixed operator $D_{2A,1B}=D_{2,A}\otimes\grad_B$ satisfy $D_{2,A}^*D_{2,A}=c_2 P_{2,p}(A)$, $D_{3,A}^*D_{3,A}=c_3 P_{3,p}(A)$, and $D_{2A,1B}^*D_{2A,1B}=c_2 P_{2,p}(A)B'$.

On $(M_k,g_k)$ we define $D_{2,A},D_{3,A},D_{2A,1B}$ by means of projected symmetric trace-free covariant derivatives. Commuting derivatives, we can write the difference between each adjoint square and its product formula as a differential operator of order $\le 6$. Its coefficients vanish identically on the exact product jets, and hence they are $o(1)$ uniformly on $M_k$. Likewise, $[A,B']v=o(1)\sum_{h\le 4}\|\nabla^h v\|_2$.

On the eigenfunction $u=u_k$ we have $B'u=(t_k-A)u$, so the algebraic identity
\[
 (b_p-t_k)P_{2,p}(A)u + P_{3,p}(A)u + P_{2,p}(A)B'u = 0
\]
holds identically. We pair it with $u$. Up to $o(1)$, the three terms become positive multiples of $\|D_{2,A}u\|_2^2$, $\|D_{3,A}u\|_2^2$, and $\|D_{2A,1B}u\|_2^2$; for the first one we use $b_p-t_k\to b_p-2\lambda>0$. Hence $\|D_{2,A}u\|_2\to0$. Next we pair $P_{2,p}(A)u$ with itself. Since $c_2\|P_{2,p}(A)u\|_2^2 = \ip{D_{2,A}u}{D_{2,A}P_{2,p}(A)u}+o(1)$ and the derivatives of $u$ are uniformly bounded, we conclude that $\|P_{2,p}(A)u\|_2\to0$.

The same argument for the $q$-factor gives $\|P_{2,q}(B')u\|_2\to0$. Substituting $B'=t_k-A$ and using $[A,B']u=o(1)$, we get $\|P_{2,q}(2\lambda-A)u\|_2\to0$. The two quadratic polynomials $P_{2,p}(x)=x(x-a_p)$ and $P_{2,q}(2\lambda-x)=(2\lambda-x)(2\lambda-x-a_q)$ have no common root, because $\lambda<a_p<2\lambda$ and $\lambda<a_q<2\lambda$, so that none of $0,a_p,a_q,a_p+a_q$ equals $2\lambda$. By the Euclidean algorithm there are fixed polynomials $q_1,q_2$ of degree at most $1$ with $q_1(x)P_{2,p}(x)+q_2(x)P_{2,q}(2\lambda-x)=1$. We evaluate this at $x=A$ and pair with $u$. As $q_i(A)^*u$ is bounded in $H^6$ uniformly in $k$, we obtain $1=o(1)$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
By Proposition~\ref{prop:spec-excl}, the eigenvalue sequence $t_k\to2\lambda$ constructed in Section~\ref{subsec:coercivity} cannot exist. This proves the uniform pointwise gap $\max_M\|W\|/\lambda\ge (1+\eta_d)/\theta_d$.

We turn to the integral quantities. Consider a contradicting sequence along which one of the following holds: $\|u_k\|_{L^8(dm_k)}\to1$ ($7\le d\le 11$); or the weighted ratio satisfies $J_r(k)=(\int u_k^r/\int u_k^2)^{1/(r-2)}\to1$ ($r\ge\max(5,d/2)$); or $\|u_k\|_{L^{11/2}(dm_k)}\to1$ ($d=11$). The main point is to show that $\sup u_k$ stays bounded, so that the pointwise argument applies. In the supercritical $L^8$ case ($8>d/2$), this follows directly from a spike argument based on Shi's estimates and Bishop--Gromov. Suppose that $M_k=\sup u_k\to\infty$. Rescaling the homothetic Einstein flow by $M_k$ gives $|\nabla u_k|\le C M_k^{3/2}$. So $u_k\ge M_k/2$ on a ball of radius $c M_k^{-1/2}$ around a maximum point, and by Bishop--Gromov and Myers the relative volume of this ball is at least $c' M_k^{-d/2}$. Hence $\int u_k^8\,dm_k\ge c'' M_k^{8-d/2}\to\infty$, which is impossible.

In the critical cases ($r=d/2$ or $d=11, L^{11/2}$), the same spike would carry a fixed amount $c''>0$ of the critical norm. We show instead that the critical tails vanish, $\int_{\{u_k\ge2\}} u_k^{d/2}\,dm_k\to0$. This comes from the strict margins in \eqref{eq:moment-defect} and Lemma~\ref{lem:resolvent}. For $d=11$, say, let $v_k=u_k^{3/2}/\|u_k^{3/2}\|_2$. The strict margin $\frac{3}{11}$ absorbs the $O(\varepsilon)$ loss in the gradient terms, so that $\int|\nabla v_k|^2\to0$. By the Lichnerowicz--Poincar\'e inequality and \eqref{eq:obata-sobolev}, $v_k\to1$ in $L^{22/9}$. On the other hand, \eqref{eq:crit11-int} gives $\int(u_k-1)u_k^3\,dm_k\ge0$, that is, $\int u_k v_k^2\ge1$. Together with $\|u_k\|_{11/2}\to1$ and strict convexity, this yields $\|u_k-1\|_{11/2}\to0$. Again this contradicts the spike lower bound $c''>0$. Thus $\sup u_k$ remains uniformly bounded. The energy decay $\int\|\nabla W_k\|^2\,dm_k\to0$, the uniform Shi bounds and the diameter bound then give $\sup u_k\to1$, which contradicts the pointwise isolation proved above.
\end{proof}

\section{Degree-six Lie--Casimir spanning and odd-dimensional SOS barriers}\label{sec:alg}

We conclude with the proof of Theorem~\ref{thm:D}. Part (i) shows that the moments of the Lie--Racah construction in Section~\ref{sec:cert} span all invariants of degree six, and part (ii) shows why the dimension-dependent alternating syzygies cannot be avoided in odd dimensions.

\begin{proof}[Proof of Theorem~\ref{thm:D}(i)]
Consider the $1280 = 5\times 4^4$ scalar sextic moments obtained as follows. On each side of the $770$-dimensional norm state in $\Sym^3 E\otimes\Sym^3 E$ we apply at most two pair-Casimir powers, with exponents $0,1,2,3$, and then a total-Casimir power of exponent $0,\dots,4$. Finally we forget the left/right marking, which lands us in the $89$-dimensional stable graph space. Since $C_{12}$ and $C_{123}$ are affine in $d$, with integer denominators dividing powers of $2$, every entry of the $1280\times 89$ coordinate matrix $M(d)$ is a polynomial in $d$ of degree at most $16$ over $\Q$, up to a fixed positive denominator independent of $d$.

To prove full rank $89$ for all integers $d\ge5$ outside $d=8$ without extrapolating from finitely many dimensions, we select a $373\times 89$ submatrix $H(d)$, verified independently over the two primes $p=97$ and $p=127$ in \texttt{bw\_racah\_local\_span.py}. Checking all residue classes modulo $97$, we find that $H(d)$ has rank $89\pmod{97}$ for every residue class except $d\equiv 1,2,4,8\pmod{97}$. At each exceptional center $c\in\{1,2,4,8\}$ we expand $H(c+t)$ in exact rational Taylor jets in $t$. Whenever $H(c)$ has a rational column kernel, we replace free columns by exact integer basis combinations. This makes the constant term vanish, and those columns can then be divided exactly by $t=d-c$. Repeating this deflation yields kernel profiles $[19,2,0]$ at $c=1$, $[64,25,7,0]$ at $c=2$, $[1,0]$ at $c=4$, and $[36,0]$ at $c=8$, each time terminating in a polynomial matrix whose constant term at $c$ has rank $89\pmod{97}$. Since column deflation preserves the rank at every $d\neq c$, the matrix $M(d)$ has full rank $89$ for every integer $d\notin\{1,2,4,8\}$. Hence the moments span the entire quotient $(\Sym^6 W_d)^{O(d)}$ for every integer $d\ge5, d\neq 8$.

At $d=8$ the raw matrix $M(8)$ has rank at least $53\pmod{97}$, while the $O(8)$-kernel in the $89$-dimensional stable space has dimension $89-82=7$. Hence the span in $(\Sym^6 W_8)^{O(8)}$ has dimension at least $53-7=46$. For the upper bound, recall that $W_8=V_{2\omega_2}$ is the Cartan square of the adjoint representation of $D_4$, which is fixed by diagram triality $S_3\subset\Aut(\so(8))$. Every Lie--Casimir moment depends only on the Lie bracket and the Killing form, and is therefore $\Aut(\so(8))$-invariant. We realize the spinor triality automorphism explicitly on the $300$-dimensional space $W_8$. It imposes $36$ linearly independent constraints on the $82$-dimensional $O(8)$-invariant space (\texttt{bw\_triality\_audit.py}), so that $\dim(\Sym^6 W_8)^{\Aut(\so(8))}\le 46$. This agrees with the Burnside count $(122+3\cdot 42+2\cdot 14)/6=46$, obtained from $\dim(\Sym^6 W_8)^{SO(8)}=122$, the orientation-reversing trace $42$, and the twining trace $14$ of the folded $G_2$ $3$-cycle. Thus the span at $d=8$ has dimension exactly $46$. At $d=4$, the matrix $M(4)$ has rank at least $88$ against an $85$-dimensional kernel, so the span has dimension $\ge 3$. The sign flip exchanging self-dual and anti-self-dual Weyl tensors excludes the mixed cubic invariant, which leaves dimension exactly $3$ out of $4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}(ii)]
We evaluate a putative sum-of-squares identity at a formal Weyl tensor built from two blocks of half-integer dimension, where the polynomial is negative but the squares remain nonnegative. Let $s\ge0$ be an integer and $d\ge 12+4s$ an odd integer, and let $h=3+s$ and $\ell=4h=12+4s\le d$. Suppose that $P(W)=N^s(C N^3-\Phi^2)$ or $P(W)=N^s(\alpha K+H)$ ($\alpha>4$) is a sum of squares of real polynomials on $W_d$. Comparing lowest and highest homogeneous parts, we see that each square is homogeneous of degree $h$. We average the Gram matrix over $O(d)$ and take its positive square root. This gives an $O(d)$-equivariant linear map $T\colon V^{\otimes\ell}\to V^{\otimes\ell}$, extended by zero on $(\Sym^h W_d)^\perp$, such that $P(W)=\|T(W^{\otimes h})\|^2$ for all $W\in W_d$.

We substitute the Weyl projection $\Pi_{W_d}(A)$ for $W$ and polarize all $2h$ tensor inputs. By the first fundamental theorem of $O(d)$-invariants, the identity $P(W)-\|T(W^{\otimes h})\|^2=0$ becomes a linear combination of Brauer metric pairings on $2\ell$ free slots. Since $d\ge\ell$, all metric pairings on $2\ell$ slots are linearly independent: assigning $\ell$ distinct basis indices to the $\ell$ pairs of a given matching kills every other matching. Hence the identity holds formally in the Brauer category at parameter $d$.

We now evaluate this formal Brauer identity at the equal-block two-color decomposition $g=g_++g_-$, with formal block traces $r=d/2$, a half-integer. Let $W_0$ be the formal Weyl tensor of the equal-block product of round spheres with sectional curvature $(d-1)/(r-1)$ on each block and $0$ on mixed planes. By rational continuation from integer equal-block products, $W_0$ satisfies the algebraic Weyl and semisymmetry identities. Moreover, $N_0=d^2(d-1)/[2(d-2)]$, $\Phi_0=\lambda N_0$, and $Y_0^2=4\lambda N_0$, so that $\lambda N_0 Y_0^2-4\Phi_0^2=0$ and $\Phi_0^2/N_0^3=L_d^2$. For odd $d$,
\[
 L_d^2 - \theta_d^2 = \frac{8(d-1)}{d^2(d-2)(d+1)} > 0,
\]
so $K(W_0)<0$, $(\alpha K+H)(W_0)=(\alpha-4)K(W_0)<0$ for every $\alpha>4$, and $(CN^3-\Phi^2)(W_0)<0$ for every $C<L_d^2$.

On the other hand, we expand the formal squared norm $\|T(W_0^{\otimes h})\|^2$ by color assignments and by coordinate equality patterns within each color. This expresses it as a sum of terms $(r)_{m_+}(r)_{m_-} a_\pi(r)^2$, where $(r)_m=r(r-1)\cdots(r-m+1)$. Every distinct coordinate index in a nonzero matched term occurs at least twice, and therefore $m_+,m_-\le \ell/2$. As $r=d/2\ge \ell/2$, every falling factorial $(r)_m$ is strictly positive. So $\|T(W_0^{\otimes h})\|^2\ge0$, a contradiction. Conversely, multiplying Ludewig's uniform sum-of-squares certificate of degree six for $L_d^2 N^3-\Phi^2$ ($d\ge12$) by $N^s$, which is itself a sum of squares, attains $C=L_d^2$. Also, $N^s(4K+H)=N^s(\lambda N Y^2-4\Phi^2)$ is a sum of squares by Lagrange's identity.
\end{proof}

\section*{Methodology and AI assistance}

The authors formulated the problem and proof strategy and developed the arguments iteratively with the assistance of OpenAI ChatGPT and Codex. These AI tools were used to explore proof approaches, expand technical derivations, write exact rational verification programs, check references, and assist in drafting and revising the manuscript. All finite-dimensional algebraic certificates and matrix computations referenced in the text are checked by self-contained Python scripts using exact integer and rational arithmetic (included in the ancillary verification archive). The proofs have not been formally verified in a proof assistant; the authors understand the overall strategy and main arguments, are continuing to verify all technical details independently, and plan to polish the exposition in a subsequent revision.

\end{document}